\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A uniform product criterion for weighted affine correlations of multiplicative functions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\bZ}{\widehat{\Z}}
\newcommand{\cP}{\mathcal P}

\newcommand{\cM}{\mathcal M}

\newcommand{\cH}{\mathsf H}

\newcommand{\cD}{\mathcal D}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\Gr}{\mathcal G}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\ph}{\operatorname{ph}}

\newcommand{\cI}{\mathcal I}
\newcommand{\cK}{\mathcal K}
\newcommand{\cR}{\mathcal R}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}

\newcommand{\cU}{\mathcal U}

\newcommand{\Prb}{\mathbb P}

\newcommand{\cE}{\mathcal E}
\newcommand{\EE}{\mathcal E}
\begin{document}
\begin{center}
{\LARGE\bfseries A uniform product criterion for weighted\\[3pt]
affine correlations of multiplicative functions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Consider multiplicative functions on affine forms with
distinct roots. Each factor has a separate weight depending
arbitrarily on the part supported on primes above a
threshold. Write $y$ for the smallest threshold.
All the functions and weights may vary with the length $X$ of the sum. We propose a proof
that a large ordinary correlation forces the product of the
functions to be at bounded pretentious distance from
$\chi(n)n^{it}$ on the primes up to $\min(y,\log X)$, with both
the conductor and $|t|$ bounded. The same conclusion holds for a
large global Gowers norm. When the thresholds are at most a fixed
power of $\log X$, we obtain a converse for the existence of
weights, subject to local nonvanishing and control of the
losses in modulus between thresholds.

The proof uses Vojdanovski's recovery of exterior conditional
means and his approximation of words on prime progressions.
We compare two different prime dilations on a common interval.
The resulting estimates transport a pairing in both directions
under changes of length. They allow the prime values under
comparison to move with $X$, including when the obstruction
disappears at every fixed prime. For labels in finite abelian
groups on moving sets of primes, we identify the information
recoverable by separate messages as the interval length
goes to infinity and then the alphabet grows. We use no hypothesis on the zeros
of $L$-functions.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.19em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{A test on primes that move with the interval}\label{sec:question}

Let $X$ be large and put $y=\log X$ and
$w=\exp(\sqrt{\log y})$. Mark an integer $m$ with the sign
\begin{equation}\label{eq:sign}
       \sigma_X(m)=(-1)^{\sum_{w<p\le y}v_p(m)} .
\end{equation}
Choose an integer $n$ uniformly in $[X,2X]$. One observer knows
all the prime factors of $n$ above $y$, with their multiplicities.
A second knows the corresponding factors of $n+1$.
What can they tell us about the two marks?

One bit from each observer suffices to predict the product of
the two marks with probability tending to one. Even with
arbitrarily large fixed message alphabets, the probability of
predicting the first mark is at most $1/2+o(1)$.
The distinction persists if the decoder also knows $n$ modulo a
fixed integer. The obstruction to predicting the first mark is
spread over a set of primes that escapes every finite set. At
each fixed prime the two sign functions eventually take the
value one.

\subsection{The product condition}

We use natural logarithms unless a base is indicated.
Write $\D=\{z\in\C:|z|\le1\}$ and $\T=\{z\in\C:|z|=1\}$.
A phase is an element of $\T$.
A multiplicative function takes the value one at one and
respects products of coprime positive integers. For $u\in\N$
and $y\ge2$ put
\[
          R_y(u)=\prod_{p>y}p^{v_p(u)},\qquad S_y(u)=u/R_y(u).
\]
A weight depending on $R_y$ can distinguish any two integers with
different parts above $y$. At the $j$-th site take
\begin{equation}\label{eq:reading}
            F_j(u)=f_j(S_{y_j}(u))\,B_j(R_{y_j}(u)),
\end{equation}
where $f_j\colon\N\to\D$ is multiplicative and $B_j\colon\N\to\D$
is arbitrary. This includes an arbitrary weight of $R_{y_j}(u)$
times $f_j(u)$, by incorporating $f_j(R_{y_j}(u))$ in the weight.
A single weight of the joint tuple of parts would change the problem.

Fix $k\ge1$, an integer $M\ge1$ and integral forms
\[
    L_j(n)=a_j n+b_j,\qquad a_j>0,\qquad
    \beta_j=b_j/a_j\quad(1\le j\le k),
\]
with distinct $\beta_j$. Take $2\le y_j\le X$, set $y_*=\min_j y_j$
and write $J_X=[X,2X]\cap\Z$. For any $M$-periodic $\psi\colon\Z\to\D$
let
\begin{equation}\label{eq:product}
          A_X(n)=\psi(n)\prod_j F_j(L_j(n)),\qquad
          g_X(p)=\prod_j f_j(p).
\end{equation}
The prime values in $g_X$ are taken at the \emph{same prime}.
Thresholds, functions and weights in \eqref{eq:reading} and
\eqref{eq:product} may all vary with $X$.

\begin{thm}[Uniform obstruction]\label{thm:main}
For every $\delta>0$ and $C>0$ there is a $K$ depending only
on $\delta,C,M$ and the forms, with the following property.
Suppose $X,y_*\ge K$ and
\begin{equation}\label{eq:big}
                 \left|\sum_{n\in I} A_X(n)\right|\ge\delta X
\end{equation}
on some interval $I\subset J_X$. There are a primitive Dirichlet
character $\chi$ of conductor $\le K$ and a real $t$ with $|t|\le K$
such that
\begin{equation}\label{eq:pret}
  \sum_{p\le \min(y_*,(\log X)^C)}
        \frac{1-\Re\big(g_X(p)\overline{\chi(p)}p^{-it}\big)}p\le K .
\end{equation}
One may replace \eqref{eq:big} by $\|A_X\|_{U^s(J_X)}\ge\delta$
for a fixed positive integer $s$, allowing $K$ to depend also on $s$.
\end{thm}

The $2^s$-th power of the interval norm is the average of the
cube product, with conjugation at odd vertices, over all integer
cubes contained in the interval. The order one convention gives
the modulus of the mean. All the bounds here are qualitative.
We may always use the exponent $1/4$ in the proof of the theorem.
The reciprocal prime mass from $(\log X)^{1/4}$ to any larger
fixed power of $\log X$ is bounded by Mertens' theorem.

\subsect{The first mark}
For \eqref{eq:sign}, take $f_1=\sigma_X$ and $f_2=1$. For every
fixed $K$ the left side of \eqref{eq:pret} with $C=1$
tends to infinity uniformly over the stated parameters.
Indeed the contribution of $w<p\le y$ contains the term
$\log(\log y/\log w)+o(1)$ and the real part of
$\sum_{w<p\le y}\overline{\chi(p)}p^{-it}/p$ with a plus sign.
For a nonprincipal character the latter sum is $o_K(1)$ by the
prime number theorem in fixed progressions with its classical
error term. For the principal character its real part is
\[
                   \int_{\log w}^{\log y}\cos(tv)\,\frac{\dd v}v+o_K(1),
\]
bounded below uniformly by splitting at $|tv|=1$ and integrating
by parts on the tail. Hence the first mark has mean $o(1)$ against
the indicators of any pair of messages and any given fixed
residue. Summing over the bounded number of outcomes gives the
prediction bound. The construction for the product of the
marks is in Section~\ref{sec:labels}.

\subsection{When weights exist}

Here and below an assertion along a subsequence includes
$X\to\infty$ and $y_*\to\infty$. By a progression we mean
the intersection of an interval with a residue class, its
step being the modulus. Write
\[
      \cD(g,\chi n^{it};Y)^2
          =\sum_{p\le Y}\frac{1-\Re(g(p)\overline{\chi(p)}p^{-it})}{p}.
\]
A large sum requires some simultaneous nonzero values at every
fixed prime. If the functions vary, such values must stay away
from zero on a common subsequence.

\begin{thm}[Existence of weights]\label{thm:choice}
Suppose $\max_j y_j\le(\log X)^C$ for a fixed $C$ and $y_*\to\infty$.
The following conditions are equivalent.
\begin{enumerate}
\item For some choice of $B_j$, on a subsequence, the
product $\prod_j F_j(L_j(n))$ has sum of modulus
$\gg X$ on a progression of bounded step in $J_X$.
\item For some choice of $B_j$ and some fixed $s\ge2$ the same
product has $U^s(J_X)$ norm bounded below on a subsequence.
\item On a subsequence one has
\begin{equation}\label{eq:criterion}
  \cond(\chi)+|t|+\cD(g_X,\chi n^{it};y_*)^2
       +\sum_j\sum_{y_*<p\le y_j}\frac{1-|f_j(p)|}{p}=O(1)
\end{equation}
for primitive $\chi$ and real $t$ which may vary. On that same
subsequence, for every prime $p$ there is an integer $n_p$ with
all $L_j(n_p)$ nonzero and
\begin{equation}\label{eq:local}
        \liminf_X\prod_j|f_j(p^{v_p(L_j(n_p))})|>0 .
\end{equation}
\end{enumerate}
In the first condition, if $k\ge2$ one can use the entire
dyadic interval. One can take the weights on the cofactor
arguments to be Dirichlet characters of bounded conductor
times imaginary powers, of modulus one there.
\end{thm}

The last sum in \eqref{eq:criterion} can matter. Take
$L_1(n)=n$, $L_2(n)=n+1$, $y_1=\log\log X$ and
$y_2=\log X$. Take $f_1=1$ and the completely multiplicative
$f_2$ equal to zero on $y_1<p\le y_2$ and one on all other
primes. The product up to $y_*$ is identically one and
\eqref{eq:local} holds. Yet the number of admissible $n$
is $o(X)$ by the divergent reciprocal mass of the intervening
primes and \eqref{eq:modulus} below. For fixed functions a
bound on the product distance forces summability of the
losses in modulus over all primes, so the extra sum is
then automatic.

The local condition accounts for prime powers as well as primes.
For example, if the two sites are $n,n+1$ and both functions
vanish on even integers, all summands vanish. The conductor,
height and distance bounds in \eqref{eq:criterion} alone would
permit this example. We prove the converse by modifying the
construction of \cite[Section 7]{P}. Opposite twists at two sites prevent local cancellation at
the exceptional primes while preserving the sum of the heights.
This sum controls the integral on the entire real interval.

\subsection{A separate assertion about global norms}

A polylogarithmic upper bound on the thresholds is unnecessary
for detecting the global norms on progressions. This part of the
argument only needs the dilation identities at fixed integers.

Let $Q_1\mid Q_2\mid\cdots$ be positive integers eventually
divisible by every fixed integer. Write $T_{b,X}A$ for the mean
of $A$ over the cell of $n\in J_X$ specified by
\[
           n\bmod Q_b,\qquad \lfloor Q_b n/X\rfloor .
\]
This projects the entire product at once.

\begin{thm}[Detection]\label{thm:detection}
Assume $y_*\to\infty$. For every fixed $s\ge1$,
\begin{equation}\label{eq:grid}
           \lim_{b\to\infty}\limsup_{X\to\infty}
                \|A_X-T_{b,X}A_X\|_{U^s(J_X)}=0 .
\end{equation}
One can replace the norm by the supremum of absolute correlations
divided by $X$ on subintervals of $J_X$ with polynomial nilsequences
of fixed bounded complexity. Both assertions hold also in a single limit as $X\to\infty$
for the projection defined by
\[
                     n\bmod q_X,\qquad\lfloor m_X n/X\rfloor ,
\]
where $q_X$ is eventually divisible by every fixed integer
and $m_X\to\infty$ through arbitrary positive integers.
There is no restriction on the size of these two parameters.

The detection statements also hold if any of the readings
\eqref{eq:reading} are replaced by arbitrary disk-valued
arrays $F_{j,X}$ with completely multiplicative phases
$\omega_{j,X}$ satisfying
\begin{equation}\label{eq:meandilation}
     \frac1X\sum_{u\le CX}
          |F_{j,X}(du)-\omega_{j,X}(d) F_{j,X}(u)|\to0
\end{equation}
for every fixed $d\in\N$ and $C>0$.
\end{thm}

In particular, a lower bound for a fixed global norm or a
correlation of the indicated type gives a sum of modulus
$\gg X$ on a progression of bounded step, along a subsequence.
Otherwise every fixed projection tends to zero in mean absolute
value. Taking a sequence of failures of uniform constants gives
the uniform statement when $X$ and $y_*$ are sufficiently large.
A progression restriction of bounded step can be put in $\psi$.
Thus the interval case of Theorem~\ref{thm:main} implies its norm
case and also its version for these nilsequence correlations.
The projection in \eqref{eq:grid} cannot in general be replaced
by a product of the individual projections, as resonance between
sites can survive their separate averaging.

\subsection{What changes when the primes move?}

Tao and Ter\"av\"ainen identified an obstruction on the product in
logarithmically averaged correlations \cite[Theorem 1.2 and
Corollary 1.6]{TTlog}. For ordinary correlations they proved
cancellation at almost all scales under failure of weak pretence
of the product \cite[Theorem 1.7 and Corollary 1.8]{TT}.
For criteria on individual functions and their powers see
Klurman, Mangerel and Ter\"av\"ainen
\cite[Theorems 1.2 and 1.7]{KMT} and, for a function differing
from one on a sparse set of primes, Renard
\cite[Theorem 1.2]{Renard}.
The ordinary two-point theorem of OpenAI
\cite[Theorem 1.2 and Corollary 1.3]{OAI7} uses strong
nonpretentiousness of one function. Quantitative two-point
estimates already allow varying functions, as in
\cite[Theorem 1.1]{Anon} and Zhu and Luo
\cite[Theorem 1.1]{ZL}. In those estimates the functions
in the sum are themselves multiplicative.
The weights in \eqref{eq:reading} can destroy multiplicativity
on all the primes above the threshold.

For these separate weights, \cite[Theorem 1.1]{P} gave a
criterion involving the product of the \emph{limiting} values
at each prime. On a subsequence one can always arrange for
all these values to exist. In the example \eqref{eq:sign} the
limiting product is identically one. Theorem~\ref{thm:main}
instead bounds the actual sum of defects, including defects
concentrated arbitrarily far out in the range of primes being
tested. This is also the new necessity assertion in
Theorem~\ref{thm:choice}. For fixed functions the existence
question was treated in \cite[Theorem 1.2]{P}.
Separate tests at faster thresholds are studied under Dirichlet
GRH in \cite{E}. There the inverse theorem gives individual
distances and simultaneous constraints on the heights, with
a lower bound $\exp((\log X)^\alpha)$ on all but at most one
threshold for a fixed $\alpha>0$. Our product test allows all
the thresholds to grow arbitrarily slowly. It gives no
cancellation criterion for an unweighted product of an even
number of copies of the Liouville function.

A concrete instance with three separate weights is also
treated in the Lean development \cite{Kel}. Its theorem
\texttt{rough\_three} allows three arbitrary bounded real
weights of the respective parts above the thresholds,
with three Liouville signs at $n-a,n,n+b$ for fixed
$a,b>0$. All three thresholds may grow arbitrarily slowly.
This instance is covered by the fixed-function result
of \cite{P} as well.

For one multiplicative function, Frantzikinakis and Host
\cite[Theorems 1.1, 2.2 and 2.5]{FH} relate approximate
periodicity, nilsequences and Gowers norms. Wu and Peng
give quantitative restrictions on polynomial phases for
two varying multiplicative functions
\cite[Theorem 1]{WPPoly} and prove ordinary nilsequence
cancellation and Gowers uniformity for two shifted copies
of Liouville or M\"obius \cite[Theorem A and Corollary 1.1]{WPNil}.
For general fixed multiplicative functions they show that
cancellation on fixed progressions, against moving nilsequences
and in higher norms are equivalent in a mean over long windows
of $\log X$ \cite[Theorem 1]{WPMove}. Their forms may be
proportional. Theorem~\ref{thm:detection} treats every sequence
of ordinary scales for our distinct roots and applies to
the residual after projection, even for the arrays
in \eqref{eq:meandilation}.

We use the recovery of exterior means from
Vojdanovski's work on ordinary Chowla correlations
\cite[Part I]{V}, in the form of \cite[Lemmas 3.1 and 3.2]{P}.
We also use and adapt the change of length argument and the
approximation on prime progressions in \cite[Appendix,
Parts A.I--A.III]{V}. We refer to the latter preprint as V,
using its Hexagon edition specified in the bibliography.
These parts of V precede the estimates for prime sums at
large imaginary heights. We do not use those estimates or
the local uniformity theorem for Liouville. The global
detection result uses the prime translations developed
in \cite[Section 10]{B} for Beatty sequences, here with
integer shifts and no hypothesis on short means.

\subsection{One calculation behind the proof}

Suppose for the moment that $f(pn)=\omega(p)f(n)$ for small
primes, with $|\omega(p)|=1$. Write the inner product with
harmonic measure, linear in the first entry, as $\ip fA$.
Take a probability $\rho$ on primes near $P$. The operation
\[
             U C(n)=\sum_p\rho_p\overline{\omega(p)}C(pn)
\]
takes an observation on blocks of length $PH$ down to one
on blocks of length $H$. For a lower observation $A$ one has
\begin{equation}\label{eq:variance}
 \begin{split}
   \sum_p\rho_p\sum_n\frac{|A(n)-\overline{\omega(p)}C(pn)|^2}{n}
   &=\|A\|_2^2-2\Re\ip A{UC}
       +\sum_m\frac{\nu(m)|C(m)|^2}{m},\\
   \nu(m)&=\sum_p\rho_p\,p\ind_{p\mid m}.
 \end{split}
\end{equation}
We use finitely supported observations. For the upper tests of
interest, the last term is close to $\|C\|_2^2$.
V, Lemma A.5 gives a way to choose $C$ with both
$\ip A{UC}$ and $\|C\|_2^2$ close to $\|UA\|_2^2$, even when
$P$ is much larger than $H$. The right side then measures
the \emph{loss of squared norm}. Preserving a positive lower
bound for a correlation need not make this loss small.

Why care about this loss? To multiply the predictions at
several sites we have to use the same prime at every site.
An approximation after averaging separately over that prime
would leave unrelated integers in the different arguments.
We will transport the pairing with $f$ both upwards and
downwards on the same bands. At the first length we choose $A$
by least squares. We then apply the calculation
\eqref{eq:variance} once, with a product of primes in place
of $p$, comparing the two ends of the full sequence of lengths.

The proof is organized around a comparison of two moving
divisors. We state it in Section~\ref{sec:reduction}.
Section~\ref{sec:translations} deduces the prime condition,
including the summability bound, from this comparison.
Sections~\ref{sec:observations}--\ref{sec:transport} construct
and transport the observations. Sections~\ref{sec:chain}--\ref{sec:orbits}
prove the comparison. Sections~\ref{sec:detection} and \ref{sec:converse} give the
global detection theorem and the converse.
Section~\ref{sec:labels} solves the prediction problem
for moving sets of primes with labels in finite abelian
groups.

\section{The comparison to be proved}\label{sec:reduction}

\subsection{Reduction to exact dilations}

We first remove the qualifications about prime powers and
absolute values. Suppose the interval assertion of
Theorem~\ref{thm:main} fails. Take a sequence with the same
positive lower bound, $X,y_*\to\infty$, on which the infimum
of the left side of \eqref{eq:pret} tends to infinity in every
fixed box of conductors and heights. By the observation after
the theorem we may use the cutoff
$y=\min(y_*,(\log X)^{1/4})$.

At each site, injectivity of $L_j$ and the lower bound give
a positive lower bound for the mean of
$u\mapsto |f_j(S_{y_j}(u))|$ on a prefix of length $C_1X$
with $C_1\ge1$ fixed. Thus
\begin{equation}\label{eq:modulus}
                  \sum_{p\le y_j}\frac{1-|f_j(p)|}p=O(1)
\end{equation}
by a variance estimate. For $p\le z=\min(y_j,X^{1/4})$ set
$c_p=1-|f_j(p)|$. On that prefix write
\[
     D(u)=\sum_{p\le z} c_p\ind_{p\parallel u},
       \qquad m=\sum_{p\le z}c_p(1/p-1/p^2).
\]
The mean of $D$ is $m+O(z/X)$ and the mean of $(D-m)^2$
is at most $m+O(z^2/X)$. Indeed each event is a difference
of two divisibility conditions. For distinct primes their
joint probability is the product of the two natural
densities up to $O(1/X)$ by counting the four sets of
multiples. Since $|f_j(S_{y_j}(u))|\le \exp(-D(u))$,
Chebyshev's inequality forces $m=O(1)$. The reciprocal
mass above $X^{1/4}$ up to $X$ is bounded.

Fix a large $W_0$. At primes $\le W_0$ put the local values
in the periodic weight, ignoring valuations above a sufficiently
large fixed cap $b$. Their total exceptional density is
$O_{W_0}(2^{-b})+o(1)$ by counting in fixed classes. At primes
$W_0<p\le y_j$ take independent unit complex numbers of means
$f_j(p)$, independently across sites, and extend them completely
multiplicatively with value one at the remaining primes.
For each realization insert these functions in \eqref{eq:reading}.
The average over realizations restores the original product
off the exceptional set and the multiples of $p^2$ at the
varying primes. Their total density is $O(1/W_0)$ by counting
on a covering prefix of length $C_1 X$. Thus a positive fraction
of the realizations still give a large sum. The expectation
of the squared distance of each new phase from its original
function up to $y_j$ is bounded by \eqref{eq:modulus}, since
$1-|f_j(p)|^2\le2(1-|f_j(p)|)$ above $W_0$. Keep a realization
with a large sum and all these distances bounded. The distance
of the products is bounded as well. We use here the usual
triangle inequality for $\cD$ and its product version.
For instance the triangle inequality follows at one prime by
realizing the three disk values as independent random phases
and using the $L^2$ triangle inequality for their differences,
then summing in the weighted Euclidean norm. For the product
use independent pairs at the different sites in this argument.
The divergence in every fixed box is preserved.

We may absorb the values on $y<p\le y_j$ in the separate
weight. Multiply the arguments by fixed positive integers
to make all slopes equal, using the dilation identities
and absorbing constant unit factors. For a common multiple
$A$ of the slopes, the substitution $n'=An$ gives shifts
$h_j=A\beta_j$ and a fixed residue restriction. Rescale $X$
accordingly. Translate the summation variable by a fixed
integer if necessary so all the new shifts are nonzero.
The residue weight is translated as well and moving either
endpoint by a bounded amount costs $O(1)$ in the sum.
Restricting to a subsequence, the normalized
endpoints and all the periodic coefficients converge.
A continuous weight in the interior of the time interval
approximates its indicator in mean at fixed accuracy.
After renaming the parameters we have
\begin{align}
 & 2\le y\le(\log X)^{1/4},\qquad y\to\infty,\qquad
    |f_j|\le1,\qquad f_j(pn)=\omega_j(p) f_j(n)
                   \quad(p\le y,\ n\ge1),                             \label{eq:law}\\
 & \left|\frac1X\sum_n a(n/X)\psi(n)\prod_{j=1}^k f_j(n+h_j)\right|
                 \ge c_0>0 .                                         \label{eq:c}
\end{align}
Here $\omega_j$ are completely multiplicative phases,
$a$ is continuous with compact support in $(1,2)$, $\psi$
is $M$-periodic, both are bounded by one, and the integer
$h_j$ are distinct and nonzero. The arrays in \eqref{eq:law} need not be
multiplicative. Write
\[
                       \Phi(d)=\prod_j\omega_j(d).
\]
Both the arrays and the phases may vary. The conclusion to
prove is that $\cD(\Phi,\chi n^{it};y)$ stays bounded for
some parameters of bounded conductor and height.

\subsection{Comparing divisors which vary with the array}

For a probability $\mu$ of finite support on positive integers,
let $d,d'$ be independent with this law, and define
\begin{align}
      \Gr(\mu)&=\E\gcd(d,d')
            =1+\sum_{l\ge2}\varphi(l)\Prb(l\mid d)^2,                 \label{eq:gcd}\\
      \EE(\mu)&=\sum_{l\ge1}l\,\Prb(l\le\log d<l+1)^2 .
                                                                    \label{eq:logcost}
\end{align}
The first quantity controls the cost of divisibility.
If $K_d(n)=d\ind_{d\mid n}$, then on Haar residues
$\int K_d K_{d'}=\gcd(d,d')$. Thus $\Gr(\mu)-1$ is the
variance of $\E_{d\sim\mu}K_d$. The second quantity allows
us to replace $d$ by a prime of comparable size while
keeping the same small variance. A dyadic interval of primes
on its own has large cost. For primes with masses proportional
to $1/p$ on a set of reciprocal mass $L$, the excess
$\Gr-1$ is at most $1/L$.

\begin{prop}[Comparison of dilations]\label{prop:compare}
Assume \eqref{eq:law} and \eqref{eq:c}. Given any sequence
$B_X\to\infty$, on a subsequence there are $R,U\to\infty$
such that
\begin{equation}\label{eq:budget}
       \log\log R+\log((\log y)/U)=o(B_X),\qquad
       R\le(\log\log y)^{1/10},\qquad
       U=(\log y)^{1-o(1)}=o(\log y).
\end{equation}
Take any laws of pairs $r,r'$ with both entries tending
to infinity in probability,
supported on integers $\le\exp(U/2)$ with all prime factors
greater than $2R$. Suppose
\begin{equation}\label{eq:close}
 r'/r\to1,\qquad \Prb(r'\equiv r\bmod m)\to1\quad(m\ge1\text{ fixed}),
\end{equation}
where the first convergence is in probability. Require, for each
of the two marginal laws $\mu$,
\begin{equation}\label{eq:cheap}
                      \Gr(\mu)=1+o(1),\qquad \EE(\mu)=o(1).
\end{equation}
Then
\begin{equation}\label{eq:comparison}
                       \E|\Phi(r)-\Phi(r')|\to0 .
\end{equation}
The conclusion holds on every further subsequence.
\end{prop}

The two draws in \eqref{eq:gcd} are independent copies of
one marginal. No independence of $r$ and $r'$ is assumed.
The freedom to prescribe $B_X$ matters. If the defect in the
product diverges very slowly, removing even a small fixed
fraction of the reciprocal mass of the primes can discard
the whole obstruction.

For comparison, the divisors in \cite[Proposition 2.2 and
Sections 4--6]{P} are fixed while the length of observation
goes to infinity. The conclusion there concerns a phase
defined by the limits at fixed primes. Here, for example, a
pair may be chosen using all the values of $\Phi(p)$ up to
$\exp(U/10)$ for the particular array under consideration.

\section{Translations in logarithmic coordinates}\label{sec:translations}

We deduce the interval assertion of Theorem~\ref{thm:main}
from Proposition~\ref{prop:compare}. Suppose in the reduction
of Section~\ref{sec:reduction} that
\begin{equation}\label{eq:divergence}
      \inf_{\cond(\chi),|t|\le B_X}\cD(\Phi,\chi n^{it};y)^2\ge B_X
              \qquad\text{for some } B_X\to\infty .
\end{equation}
Such $B_X$ exist after slowing the growth of the boxes.
Apply the proposition for this choice, and use its $R,U$.

A direct comparison of a prime $p$ with one close to $dp$
would leave an unknown phase at the second prime. We first
determine how the prime values change under translations
$\log p\mapsto\log p+h$, together with changes of residue.
We need this for $h$ almost as large as $\log p$. Iteration
of comparisons for bounded $h$ would accumulate an unknown
number of errors.

\subsection{Prime distributions}

Choose $m\to\infty$ with $m=o(B_X)$ and $m=o(\log U)$. Choose
$V$ uniformly from the $m$ numbers
\[
                  V=4^{-j}U/10,\qquad 1\le j\le m,
                    \qquad V_*=\min V .
\]
Work on $[V,2V]$ in the logarithmic variable. Use a factorial
$q$ tending to infinity sufficiently slowly, with all its
prime factors $\le 2R$, and a width $\rho\downarrow0$
sufficiently slowly. For $u\in G=(\Z/q\Z)^\times$ and
$v\in[V,2V]$, denote by $P(v,u)$ a uniform prime in
\[
                  v\le\log p<v+\rho,\qquad p\equiv u\bmod q.
\]
By the prime number theorem in fixed progressions followed by
diagonal selection, the number of choices is
$\asymp \rho e^v/(v\varphi(q))$, uniformly. The smallest prime
used exceeds $2R$ for all large $X$, by \eqref{eq:budget}.

At fixed $V$, suppose $v$ has density $\ll1/V$ and $u$
is independent uniform. A particular prime has probability
$\ll1/p$ by integration over an interval of length $\rho$.
Each unit interval of logarithms has probability $\ll1/V$.
The first bound gives $\Gr=O(1)$ since
$\sum_{V\le\log p\le 2V+1}1/p\ll1$. Both conclusions also
hold for the product of two independently chosen primes of
this kind at the same $V$. Indeed the probabilities of
divisibility by $p,p^2,p\ell$ for distinct primes $p,\ell$
are respectively $O(1/p),O(1/p^2),O(1/(p\ell))$.
Use \eqref{eq:gcd} and condition on one prime for the
unit intervals.

The prime supports at different $V$ are disjoint, and the
intervals of logarithms for one prime, or for products of two,
have bounded multiplicity. Therefore after averaging over $V$
the two excesses $\Gr-1,\EE$ are $O(1/m)$. These conclusions
remain valid on choosing $V$ uniformly from a positive
proportion of the intervals. All numbers used here are
$\le \exp(U/2)$.

\subsection{Recovering a character}

For each $V$ prescribe $|h|\le V/8$ and $b\in G$.
Choose $v$ uniformly in $[V,2V]\cap[V-h,2V-h]$ and $u$ uniformly
and independently in $G$. Given $v,u$, take independent primes
in the two factors of
\[
       Z=\Phi(P(v+h,ub))\overline{\Phi(P(v,u))},
                   \qquad B_V(h,b)=\E Z .
\]
For an independent copy $Z'$ at the same $V,h,b$, write the
cross products of the four prime draws as
\[
       r=P(v+h,ub)P(v',u'),\qquad r'=P(v,u)P(v'+h,u'b).
\]
They agree modulo $q$ and their logarithms differ by at most
$2\rho$. They satisfy the cost bounds just proved. The
conclusion \eqref{eq:comparison} gives $\E_{V,Z,Z'}|Z-Z'|\to0$.
Since $\E(|Z-Z'|^2\mid V)=2(1-|B_V(h,b)|^2)$ and
$|Z-Z'|\le2$, we can select nearly maximizing $h,b$
separately for each $V$ before applying the proposition.
This gives
\begin{equation}\label{eq:rigidity}
       \E_V\sup_{h,b}\big(1-|B_V(h,b)|\big)=o(1).
\end{equation}
In particular the supremum is $o(1)$ uniformly outside a
proportion $o(1)$ of the intervals. On the remaining intervals
put $\gamma_V(h,b)=B_V(h,b)/|B_V(h,b)|$. The expected squared
distance from $Z$ to $\gamma_V(h,b)$ is uniformly $o(1)$.
The function $B_V$ is continuous in $h$, by translation in $L^2$
of the bounded function $\E\Phi(P(v,u))$ extended by zero,
and $B_V(0,1)$ is positive real.

For $h,l,h+l$ in the allowed range, restrict to $v,v+h,v+h+l$
in $[V,2V]$. The permissible starts have length at least $V/2$.
Using the same middle prime for the two translations, the
three mean square estimates give, uniformly,
\begin{equation}\label{eq:cauchy}
       \gamma_V(h+l,bc)
          =\gamma_V(h,b)\gamma_V(l,c)+o(1).
\end{equation}
The fact that the error is uniform on the entire interval of
translations is useful even if $V$ is very large compared to
the reciprocal of the error.

For $g(b)=\gamma_V(0,b)$, the mean of $g(bc)\overline{g(b)g(c)}$
is $1+o(1)$. By Fourier expansion this is
$\sum_\xi|\widehat g(\xi)|^2\overline{\widehat g(\xi)}$
with the probability normalization. Parseval gives a character
$\chi_V$ with $\widehat g(\chi_V)=1+o(1)$.
Averaging \eqref{eq:cauchy} in $c$ against
$\overline{\chi_V(c)}$ gives $g(b)=\chi_V(b)+o(1)$ uniformly.

On the real interval write $\gamma_V(h,1)=\exp(iA(h))$ with
$A$ continuous and $A(0)=0$. The additive defect of $A$ is
uniformly $o(1)$ as a real number by connectedness of the
domain of $(h,l)$ and the value at the origin. Subtract the
line through the endpoint values on $[0,V/8]$. The remainder
vanishes at both endpoints and has midpoint defect $o(1)$
by applying the additive relation to the two halves of each
argument. Each point is the midpoint of an endpoint and
another point of the interval. Thus the supremum of the
absolute remainder is at most half itself plus $o(1)$.
Using negative arguments and \eqref{eq:cauchy} now gives
real numbers $t_V$ with
\begin{equation}\label{eq:gamma}
               \gamma_V(h,b)=e^{it_V h}\chi_V(b)+o(1)
\end{equation}
uniformly. This derivation uses no bound on the size of $t_V$.

\subsection{Bounding conductor and height}

If $h=h_V=o(1)$ and $b=b_V$ reduces to one modulo every
fixed integer eventually, uniformly in these intervals,
we may compare the two primes defining $Z$ directly.
Proposition~\ref{prop:compare} and \eqref{eq:gamma} give
\begin{equation}\label{eq:tiny}
                 \E_V|e^{it_V h_V}\chi_V(b_V)-1|=o(1)
\end{equation}
over the good intervals. It follows that on at least half
of all the intervals both $|t_V|$ and $\cond(\chi_V)$ are
bounded by a common fixed constant, after extraction.

Indeed, otherwise on a subsequence a positive proportion would
exceed an arbitrarily slowly growing bound in at least one
of these quantities. At large heights take $h_V=\pi/t_V$
and $b_V=1$. For the remaining large conductors, choose a
factorial tending sufficiently slowly to infinity, dividing $q$
and smaller than the growing bound. The character is nontrivial
on the kernel of reduction to this factorial. Its image there
contains a point at distance at least one from one. Take $b_V$
mapping to this point, $h_V=0$. Elsewhere take the identity
translation. This contradicts \eqref{eq:tiny}.

\subsection{Putting many small defects into one divisor}

Choose $V$ uniformly in the subfamily just obtained.
Write $\chi_V^*$ for the inducing primitive character and
put $g_V(p)=\Phi(p)\overline{\chi_V^*(p)}p^{-it_V}$ at primes
above $2R$, with arbitrary unit values at the other primes.
Extend completely multiplicatively. For $Y=\exp(V_*/100)$,
\eqref{eq:divergence} gives
\begin{equation}\label{eq:remaining}
             \sum_{2R<p\le Y}\frac{1-\Re g_V(p)}p
                              \ge B_X-o(B_X).
\end{equation}
The reciprocal mass lost at the two ends is
$O(1+\log\log R+\log((\log y)/U)+m)$ by Mertens' theorem.

Choose one of the following three lists of nonnegative numbers
on the primes in \eqref{eq:remaining},
\[
            1-\Re g_V(p),\qquad (\Im g_V(p))_+,\qquad
                         (-\Im g_V(p))_+ .
\]
We can take a list $c_p$ with $S=\sum c_p^2/p\gg B_X$ since
the sum of the three squares at $p$ is $2(1-\Re g_V(p))$.
Include each prime in $d$ independently to exponent one with
probability $c_p/(pS)$. We have
\begin{align}
  \Gr(\mathcal L(d\mid V))
     &=\prod_p\left(1+(p-1)\frac{c_p^2}{p^2S^2}\right)\le e^{1/S},
                                                                \label{eq:sparse}\\
   \E(g_V(d)\mid V)
     &=\exp\left(\sum_p\frac{c_p(g_V(p)-1)}{pS}+o(1)\right).
                                                               \label{eq:angle}
\end{align}
The error in the exponent is $O(\sum_p 1/(pS)^2)$.
In the first case the real part of the exponent is $-1+o(1)$.
In the other cases its imaginary part is $\pm1+o(1)$ and its
real part is $\le o(1)$. Hence the expectation stays a fixed
distance from one. Also $\E(\log d\mid V)\ll V_*/S$, by
$\sum_{p\le Y}(\log p)/p\ll\log Y$. We may condition on
$\log d\le V_*/10$, keeping both conclusions, by positivity
in \eqref{eq:gcd} for the first.

Choose $v,u$ and the two primes as above with $h=\log d$,
$b=d\bmod q$ and write $P_1=P(v,u)$, $P_2=P(v+h,ub)$.
The integers $dP_1$ and $P_2$ agree modulo $q$ and their
logarithms differ by at most $2\rho$. Their laws obey
\eqref{eq:cheap}. To see this for $dP_1$, the factors of $d$
are all smaller than all the possible auxiliary primes, so
the two gcds multiply exactly. For draws on different
intervals the prime gcd is one and the expected gcd of the
small factors is at most $1+o(1)$ by \eqref{eq:sparse} and
Cauchy--Schwarz in \eqref{eq:gcd}. On the same interval,
conditionally on the small factors, the expected prime gcd
is bounded by the $O(1/p)$ atom bound. The cost here is bounded
and the probability of the same interval is $O(1/m)$.
The mass estimate on unit intervals is unchanged when we
translate by $\log d$ at fixed $d$, then average over $d$.
The enlarged ranges of logarithms still have bounded multiplicity.
The estimates for $P_2$ follow directly from the prime
distribution. Both integers are $\le\exp(U/2)$.

Consequently
\[
           \E|\Phi(d)-\Phi(P_2)\overline{\Phi(P_1)}|\to0 .
\]
By \eqref{eq:rigidity}--\eqref{eq:gamma}, the second term inside
the modulus is $\chi_V(d)d^{it_V}$ up to $o(1)$ in mean absolute
value, with a bound uniform in the allowed $d$ on these intervals.
We obtain $\E|g_V(d)-1|\to0$, contradicting \eqref{eq:angle}.
This proves the interval assertion of Theorem~\ref{thm:main}
subject to Proposition~\ref{prop:compare}.

\section{The observations at the first length}\label{sec:observations}

We now start the proof of Proposition~\ref{prop:compare}.
There will be two different approximations. At the first
length we need a good fit against structured tests. When we
change length we will need mean square control along specific
dilations. The distinction matters even for functions of
modulus one.

\subsection{Tests and inner products}

On positive integers use the inner product
\[
                 \ip A B=\sum_{n\ge1} A(n)\overline{B(n)}/n,
                   \qquad \|A\|^2=\ip A A.
\]
In pairings at least one factor has finite support. Use a
subscript for restriction of the sum, and $\|A\|_W$ for the
norm with an extra nonnegative weight $W$ inside the sum.
For a positive integer $h$ put $[h]=\{0,\ldots,h-1\}$.
Our aligned blocks are $b h+[h]$, $b$ integral, using zero
extension at the left endpoint if necessary.

Use the conventions of V, Part A.I. We specify a fixed finite
list of filtered nilmanifolds $G/\Gamma$ and Lipschitz
functions $F:G/\Gamma\to\D$. The groups are connected,
simply connected and nilpotent. The filtrations start with
$G=G_0=G_1$, are rational, have connected closed levels,
satisfy $[G_i,G_j]\subset G_{i+j}$ and end at $G_{d+1}=1$
for some fixed $d$. Use rational adapted bases and the
associated quotient metrics. A word is
$F(g(n)\Gamma)$ with $g$ polynomial for this filtration.
A wave is a word restricted by an interval indicator, with an
optional constant phase. A test of cost $K$ at length $h$
belongs on \emph{each} aligned block to $K$ times the closed
convex hull of zero and the waves. Combinations need not agree
between blocks. We may enlarge a fixed list, for instance to
take products and conjugates. The cost of a product is at most
the product of the costs on passing to the product list.

A bound for complexity in qualitative assertions allows any
fixed bounds for degree, dimension, rational data and Lipschitz
norms, in the conventions of \cite{LSS}. Up to a choice of
adapted bases only finitely many spaces then arise. The
observables have finite uniform nets at every fixed accuracy.
In the argument that iterates a change of length we fix the
list of observables \emph{before} iterating. Integer affine
restriction preserves words. Waves on $[h]$ from a fixed list
have uniform nets of size $h^{O(1)}$ at accuracy $h^{-C}$ for
fixed $C$. Indeed reduce the Taylor coefficients successively
into compact sets by right multiplication by lattice polynomials
$\gamma^{\binom nj}$, $\gamma\in G_j\cap\Gamma$. The coordinates
and their derivatives then have polynomial growth on the
block, as in V, Part A.I.

We use the following two estimates on an interval $I$ with
counting probability. For $|v|\le1$ and $s>d$ with $s\ge2$,
\begin{equation}\label{eq:direct}
     |\E_I v A|\ll K\|v\|_{U^s(I)}^\alpha
\end{equation}
if $A$ has cost $K$ on that interval. Here $\alpha>0$ can
depend on the fixed complexity and $s$. This power form
follows from the proof of V, Lemma A.7. At fixed complexity
the Lipschitz bound for completion of the last cube vertex
is fixed. To error $\delta$ the word there is a sum of
$O(\delta^{-O(1)})$ products of bounded functions of the
other vertices, by partitioning those coordinates into cells
of diameter $c\delta$. Use the filtration extended by trivial
levels. On a cyclic group of size $2^{s+5}|I|$, average the
increments with the difference law of two uniform integers
in $[\max(1,\lfloor\delta |I|/(100s)\rfloor)]$. Smooth the
interval cut by one such integer, at mean cost $O(\delta)$.
The Fourier $\ell^1$ costs of the increment densities and
the smoothed indicator are $O_s(\delta^{-1})$ by Parseval.
Gowers--Cauchy--Schwarz, after assigning the resulting linear
phases to vertices, gives the bound
$O(\delta)+O(\delta^{-O(1)})\|v\|_{U^s(I)}$ for one wave.
This gives \eqref{eq:direct} by optimization and convexity.

Conversely a fixed lower bound on $\|v\|_{U^s(I)}$, $s\ge 4$,
gives a positive correlation in modulus with a word of
bounded complexity by Green, Tao and Ziegler
\cite[Theorem 1.3]{GTZ}. For $s=3$ one can first raise the
order to four. Extend by zero on a cyclic group of size
$100|I|$ and use monotonicity there. In both orders the
cyclic norm of the interval indicator is bounded below,
and division by this norm gives the interval norm since
supported cubes lift to integer cubes. See also the
quantitative version \cite[Theorem 1.2]{LSS}.
As always we can normalize the observable to take values
in the disk, losing a fixed factor. For $s=2$ use Fourier
analysis. In all cases a fixed finite list suffices.

\subsection{The input on exterior means}

In \eqref{eq:law} take limits of the phases at every fixed
integer along a subsequence. For positive reduced rationals
extend $f_j(u/v)=f_j(u)\overline{\omega_j(v)}$, and put
$f_j=0$ on nonpositive rationals. The dilation identities
extend to rational arguments, by cancellation. Take joint
limits on compact time windows of
\[
       \sum_{n\ge1}\frac1n
       \delta_{(n/X,\,n,\,(f_j(n+i))_{j,\,i\in\Q})}
       \quad\text{on}\quad (0,\infty)\times\bZ\times(\D^k)^\Q .
\]
Write $\cM$ for the resulting measure, $t,z$ for the first
two coordinates (the base), $Y_i$ for the vector at $i$.
The base law is $\dd t/t$ times Haar measure. Translation $S$
by one on residues and indices preserves the law. Dilation
$D_d$ multiplies $t,z$ by $d$ and takes $Y_{j,i}$ to
$\lim_X\omega_j(d)\,Y_{j,i/d}$. Its image law is $K_d\cM$
by substitution. Put
\[
                 M_j=\E[Y_{j,0}\mid t,z,(Y_i)_{i\ne0}].
\]
This conditional mean can be defined separately on compact
time windows. It transforms under dilation in the same way
as the letter at zero since dilation is an isomorphism onto
the slice $d\mid z$ and permutes the other indices.

We use two facts from \cite[Lemmas 3.1 and 3.2]{P}, the
vector version of V's exterior measurability and recovery
argument. Each $M_j$ is measurable from the base and the
letters outside \emph{any} prescribed finite set of indices.
Also there are powers of two $R\to\infty$ and disk-valued
observations $O_j=O_{j,R}$ on this law with the following
properties. Write $\cR=[R,2R)\cap\{\text{primes}\}$ and use the
uniform law on $\cR$.
\begin{enumerate}
\item The words $(O_j\circ S^v)_{v\in[R]}$ lie almost surely
in deterministic lists of log cardinality $o(R/\log R)$.
\item In the integer realizations described below,
\begin{equation}\label{eq:recover}
       \E_{r\in\cR}\sum_j\sum_{X/16\le n\le5X}
       \frac{|O_j(rn)-\omega_j(r) M_j(n)|^2}{n}=o(1).
\end{equation}
\end{enumerate}
We use the width parameter $16$ in that recovery result and
restrict the nonnegative error to the first dyadic range.
The assertion on the limiting law has $O_j\circ D_r$ on the
left inside the difference and uses the limiting phase.

For clarity, first take $X$ to infinity at fixed $R$, as in
\cite[Section 4]{B}. Approximate the countably many observations
by disk-valued continuous cylinder functions in local $L^2$.
Evaluating the latter at the atoms with approximation indices
increasing slowly gives realizations on the integers with the
required joint limits. Indeed any fixed readings at $dn+v$
are compositions with $S^vD_d$ in the limiting law by the
cylinder calculation, and the corresponding local squared
errors are bounded by $d$ times those on an enlarged window.
Use a diagonal subsequence over fixed affine readings, compact
windows and a countable dense family of continuous tests.
Time endpoints and fixed residue conditions cause no problem
since endpoints have zero mass and residue conditions are clopen.
For a word of fixed length the mean distance to the
nearest word of its prescribed list tends to zero. Indeed
the distance to a finite set is continuous and vanishes
almost surely in the law. Only
after taking these limits do we let $R$ increase. Equivalently,
use a sufficiently slow diagonal choice of $R$ satisfying the
two restrictions on $R$ in \eqref{eq:budget}. We may impose
$R\le(\log((\log y)/1000))^{1/100}$ as well.

\subsection{Testing with and without a divisibility weight}

Put $I_0=[RX,4RX]\cap\Z$ and
\[
              W(n)=\E_{r\in\cR} K_r(n),\qquad K_r(n)=r\ind_{r\mid n}.
\]
We call a factor $K_r$ a divisibility mark. Given a test of
bounded cost and fixed complexity at length $R$, we have,
uniformly,
\begin{equation}\label{eq:obs}
                   \ip{f_j W}A_{I_0}=\ip{O_j}A_{I_0}+o(1).
\end{equation}
Here the choice of the test on a block may depend on all the
values and residues on that block or elsewhere.

We use cancellation on cubes for the passage to $M_j$,
then \eqref{eq:recover} for the passage to $O_j$, and
finally concentration on the dictionary for the removal
of $W$.

First replace $f_j$ by $M_j$ in the left side. In the limit
law every product of translates of $(Y_{j,0}-M_j)/2$ at
distinct integer positions, with any conjugations, has zero
integral against any bounded base weight of compact time
support. Condition on the exterior at one of the positions,
using the finite exclusion property for all other means.
For a fixed $s\ge2$ consider the $U^s$ norm on a block of
length $R$ of the half difference multiplied by $W$. Its
$2^s$-th power, averaged over aligned blocks, is
\begin{equation}\label{eq:deg}
                  \ll_s (1+\log R)^{2^s}/R
\end{equation}
in the limit. Indeed the alignment is a base condition modulo
$R$, coprime to the primes of $\cR$. Cubes with distinct
vertices give zero. The fraction of other cubes is $O_s(1/R)$,
and H\"older gives the displayed bound, using
\begin{equation}\label{eq:momW}
         \int_{\bZ}|W(z+v)|^m\,\dd z\ll_m(1+\log R)^m .
\end{equation}
To see the latter, $g$ distinct primes among $m$ draws give
an integral at most $(2R)^{m-g}$ and have total probability
$O_m(|\cR|^{g-m})$. These moment bounds hold also conditionally
on alignment. Truncate the weighted half difference at
$R^\kappa$ in modulus. By \eqref{eq:momW} and H\"older,
at any fixed $\kappa>0$ the errors in the cube moment and
the mean absolute error are smaller than any prescribed
power of $R^{-1}$, by using sufficiently high fixed moments.
Divide by $R^\kappa$, apply \eqref{eq:direct} with $s$
large enough, and restore $R^\kappa$ with $\kappa$ small
compared to $\alpha/2^s$. This gives $o(1)$ also for the
blockwise supremum of correlations. All the fixed-block
averages pass to the law since they are continuous in finitely
many letters and residue data. Harmonic weight varies by
$1+O(1/X)$ inside a block. Partial end blocks cost $o(1)$.

Next replace $M_j$ by $O_j$ in this marked measure. For each
$r$ use $u=rn$ and $M_j(rn)=\omega_j(r)M_j(n)$ in limiting
mean square. The interval for $n$ is inside that in
\eqref{eq:recover}, so the error is $o(1)$ by Cauchy--Schwarz.

Finally delete $W$ on $O_j\overline A$. For any prescribed
word $b(v)$ of modulus at most one the random variables
\[
             \frac1R\sum_{v\in[R]} (K_r(z+v)-1)b(v)
                  \quad(r\in\cR)
\]
are independent, centered and bounded by three on Haar
residues, including under alignment. The expected maximum
of the modulus of their average over a list of $L$ choices
of $b$ is $O(\sqrt{\log(2L)/|\cR|})$ by Hoeffding's inequality.
For the products of the observation words and wave nets at
any fixed accuracy this tends to zero. Pass to mixtures
by convexity and let the net error tend to zero. The
integer realization error at fixed $R$ tends to zero even
with the mark since $W\le 2R$. This proves \eqref{eq:obs}.

\subsection{Selecting a test by squared error}

Fix $l\ge\max(4,k+1)$. After further extraction there are,
for each precision index $a_1=1,2,\ldots$, disk-valued $G_j$
supported on $I_0$, single words on each block intersected
with $I_0$, from a fixed list depending on $a_1$. They have
the two properties
\begin{align}
 &\E_{I}\|O_j-G_j\|_{U^l(I)}
                        \le o_{a_1}(1)+o(1),                  \label{eq:smalllocal}\\
 &\left|\ip{f_jW-G_j}A_{I_0}\right|
                        \le K(o_{a_1}(1)+o(1))                \label{eq:least}
\end{align}
where $I$ ranges over the full aligned $R$-blocks in $I_0$.
In the second line $A$ is any test of cost $K$ at length $R$
from any fixed list, even one depending on $a_1$. The $o(1)$
is taken first for each such choice. The bound in the limit
superior is independent of this list.

Here are details of the minimization, as in \cite[Section 6]{P}.
Exhaust a countable collection of finite lists by nested finite
lists. Use all rational data and dense families of disk-valued
observables. Include the zero word. On a subsequence the
infimum of $\sum_j\|O_j-G_j\|_{I_0}^2$ for each list has a
limit. These limits decrease to some $e_*$. Take near minimizers
from the $a_1$-th list, with limiting errors $e_*+\Delta_{a_1}$
where $\Delta_{a_1}\to0$. No further subsequence and no other
fixed complexity can give limiting error below $e_*$, by
uniform approximation of the observables.

If $O_j-G_j$ pairs with a test of cost one by at least $\delta$
in modulus, choose a wave on each block making the real part
at least $\delta/2$ in total. Each cut can be approximated in
block mean to arbitrary fixed accuracy by a Lipschitz function
of $n/(2R)\bmod1$, with the endpoints included by a rotation
and a finite net. Add a sufficiently small constant multiple
of these waves to $G_j$ and project pointwise onto $\D$.
The result is approximable by single words on product spaces
of fixed complexity. Projection cannot increase the error
from $O_j$. Expanding the square shows a gain $\gg\delta^2$,
for sufficiently accurate approximations. This proves the
second estimate, by \eqref{eq:obs}. If the first estimate
fails, a positive proportion of blocks have a fixed lower
bound for the norm. The inverse theorem on these blocks and
independent choice of phases produce the same contradiction.

\subsection{A correlation with a common initial prime}

For $r\in\cR$ put
\begin{equation}\label{eq:cr}
          c_r=\frac1X\sum_n a(n/X)\psi(n)
                         \prod_j G_j(r(n+h_j)).
\end{equation}
Then
\begin{equation}\label{eq:crlarge}
                 \E_r |c_r|\ \ge\ c_0-o_{a_1}(1)-o(1).
\end{equation}
With $O_j$ in place of $G_j$ the average against
$\overline{\Phi(r)}$ gives \eqref{eq:c} up to $o(1)$.
Indeed by exterior measurability one may condition at the
distinct shifts successively, replacing $f_j$ by $M_j$.
Now use \eqref{eq:recover} and Cauchy--Schwarz at each shift.

We give the replacement by $G_j$ since it is important that
\eqref{eq:smalllocal} gives no approximation in mean square.
Use $rn=x+v$ with $x$ an aligned block start and $v\in[R]$.
With $D_j$ denoting either set of observations the resulting
expression is
\begin{equation}\label{eq:initialmarked}
 \frac{1}{RX}\sum_x\frac Rr a(x/(rX))
      \sum_{v\in[R]} K_r(x+v)\psi\big(r^{-1}(x+v)\big)
                       \prod_j D_j(x+v+r h_j)+o(1),
\end{equation}
where the inverse is modulo $M$. Uniform continuity permits
freezing the time weight. All the used positions lie inside
$I_0$ for large $X$, by compact support. On averaging over
$r$ one can delete $K_r$ with mean absolute error $o(1)$.
Indeed insert arbitrary fixed unit multipliers for $r$.
On each block, after fixing $x\bmod M$ and a discretization
of $x/(RX)$, the product words for all $r$ are determined
by a bounded number of consecutive words from each list.
The log count is $o(R/\log R)$, also for the $G_j$ by using
wave nets. The same centered sum argument as for
\eqref{eq:obs} applies, with a different prescribed word for
each $r$ in each list entry. Alignment and the fixed residue
are coprime to these primes. Take the supremum over list
entries before averaging over blocks. This explains why a
test selected using the divisibility of $x+v$ itself is
allowed.

We record the prime replacement used here and later.
For $w\ge2$ write
\[
        \Lambda_w(m)=\prod_{q<w,\ q\ {\rm prime}}
              (1-1/q)^{-1}\ind_{q\nmid m}.
\]
For the von Mangoldt function $\Lambda$ and fixed $s\ge2$,
Tao and Ter\"av\"ainen \cite[Theorem 1.4]{TTprime} give
\begin{equation}\label{eq:sieve}
     \lim_{w\to\infty}\limsup_{Q\to\infty}
                      \|\Lambda-\Lambda_w\|_{U^s([1,Q])}=0 .
\end{equation}
In a prime field a product on linear forms with a distinguished
form independent of each of the $m$ others has mean bounded
in modulus by the $U^m$ norm of the distinguished function if
the others are bounded by one. For each of the other forms
translate in a direction fixing it and increasing the distinguished
form by one, then apply Cauchy--Schwarz. This removes that form
and its previous translates while introducing a new independent
difference. No supremum bound on the distinguished factor is
required. To use this on boxes of comparable side $Q$, embed
them in a prime field of size between $C Q$ and $2C Q$ with
$C$ large for the fixed forms and use zero extension. Box
cutoffs can be included as extra factors. The normalization
cost is bounded. Supported cubes on an interval lift by the
parallelogram identities, so the cyclic norm of the extended
function is bounded by the interval norm, and conversely up
to a constant at comparable lengths.

Telescope the product without $K_r$, and take one changed
factor at a time. After freezing $x$ and splitting $r\bmod M$,
put the bounded coefficients independent of $v$ outside the
$v$-average. By Cauchy--Schwarz in $r$ it suffices to bound
the prime average of the squared modulus of this $v$-average.
The character expansion of the fixed residue weight in $v$
has a bounded number of terms. Replace the prime average by
the integer average weighted by $\Lambda$, at cost $o(1)$ by
the prime number theorem and deletion of higher prime powers.
Use \eqref{eq:sieve} to replace $\Lambda$ by $\Lambda_w$.
In fact after expanding the square the forms other than $r$
are $v+h_jr,v'+h_jr$ and the two box variables. Use the
preceding bound with order at least $2k+2$. The restriction
to $[R,2R)$ is a difference of prefixes. Linear phases on
$r$ from the fixed residue restriction leave the norm of
order at least two unchanged on supported cubes. Thus the
error tends to zero with $w$ after the limit in $R$.

At fixed $w$ bound the nonnegative sieve weight by a constant
depending on $w$ and take the integer mean of the square.
Since the inner average has modulus at most one, we can
bound the square by its modulus and align the phases in $r$.
The same linear forms argument, now distinguishing the
difference at $v+h_jr$, gives a bound by a constant times
its $U^l$ norm. To see the order count, the other forms are
$r$, the $k-1$ remaining positions and possibly $v$.
Since we arranged $h_j\ne0$ in Section~\ref{sec:reduction},
none of these forms is proportional to the distinguished
one, and the count is at most $k+1$.
The difference extends by zero from a bounded number of
neighboring blocks. Its group norm is bounded by the sum
of their interval norms. Averaging over $x$ and using
\eqref{eq:smalllocal} gives a quantity tending to zero as
$a_1\to\infty$ for fixed $w$. Let $w$ grow last. This proves
\eqref{eq:crlarge}.

\section{Deleting a mark in two directions}\label{sec:grid}

The weight $W$ from the first length will be present at
much longer lengths. We first isolate the estimate that
allows us to carry it through a calculation of squared norms.
A word along a progression of step $p$ can have completely
unrelated choices on the $p$ residue classes. In a product
of two such arrays there may be no long interval on which
either array is a single word in the original variable.

\begin{lem}\label{lem:grid}
Let $R\to\infty$, let $p,q>2R$ be primes in $[P,2P)$,
possibly equal, and take $h\ge R$. Suppose
\[
                  Ph\le Z^{1/10},\qquad
                        \prod_{r\in\cR}r\le Z^{1/10}.
\]
On every progression of $h$ terms of step $p$ let $B_p$
have cost at most $K$ in the progression index, and assume
the corresponding property for $B_q$ with step $q$.
For any interval $I\subset[Z,2Z]$,
\begin{equation}\label{eq:two}
        \left|\sum_{n\in I}\frac{(W(n)-1)B_p(n)
                           \overline{B_q(n)}}n\right|
                      \ll K^2 R^{-c}
\end{equation}
for $c>0$ depending only on the fixed lists. The same
conclusion holds if the costs are imposed separately on
each residue in aligned blocks of length $Ph$.
\end{lem}

\begin{proof}
For the last assertion split a progression at block
boundaries into at most three pieces. Divide by the costs
so we can work at cost one. Write $F=W-1$.
The Haar moment bounds \eqref{eq:momW} hold with $F$ in
place of $W$. On the full dyadic interval with harmonic
weight, residue averages of translated bounded functions
of these residues differ from the corresponding Haar averages
times the mass by $O(Z^{-9/10})$ times their supremum norms,
by summation on classes. The same absolute bound holds
on a subinterval. Here $R\ll\log Z$ by the prime number
theorem.

Consider the real array $F_x(a,b)=F(x+pa+qb)$ on $[h]^2$.
Use a cube $(a_\epsilon)_{\epsilon\in\{0,1\}^s}$ uniform
among all integer cubes in $[h]$, and independently a
cube $(b_\tau)$ with the same law. Write $a_\epsilon=
a+\epsilon\cdot u$, $b_\tau=b+\tau\cdot v$. With $x$ drawn
from the full dyadic interval with harmonic probability,
\begin{equation}\label{eq:doublecube}
       \left|\E_{x,a_\bullet,b_\bullet}
               \prod_{\epsilon,\tau} F_x(a_\epsilon,b_\tau)\right|
                     \ll_s (1+\log R)^{2^{2s}}/R .
\end{equation}
We can replace the residues of $x$ by Haar residues at
negligible cost. Expand each $F$ as an average of $K_r-1$.
A prime appearing only once gives zero. For a group of
$m\ge2$ vertices with the same $r$, its factor in the
conditional expectation at given cubes is bounded by
\[
      O_m(r^{m-2})+
          r^{m-1}\ind_{\text{all positions in the group
                                    coincide modulo }r}.
\]
Indeed only the term using all $m$ indicators can exceed
the first bound. For any two distinct vertices at least
one increment $u_i$ or $v_i$ has coefficient $\pm p$ or
$\pm q$ in the difference. This is a unit modulo $r$.
The proportion of cubes with a collision at this pair is
$O_s(1/r+1/h)$ by counting in the box of origins and
increments, of size comparable to the number of allowed
cubes. Use this saving for just one group and the trivial
$O_m(r^{m-1})$ for all others. Counting the prime choices
as for \eqref{eq:momW} proves \eqref{eq:doublecube}.

Truncate $F$ at $R^\kappa$ and divide it by $R^\kappa$,
writing $D_x$ for the resulting array. As in
\eqref{eq:deg}, before division the errors in the product
moment and the first moment are $O_{A,\kappa}(R^{-A})$
for any fixed $A$. Translate the original sum by $pa+qb$
and average in $a,b$. Moving the weight and endpoints costs
$O(RPh/Z)$. Thus we may work with the average on the grid
and the original $x$-weight.

Apply \eqref{eq:direct} in $a$ to remove $B_p$ at fixed
$x,b$. By H\"older, after division the resulting bound is
a fixed positive power of
\[
          \E_{x,b}\big\|a\mapsto
              D_x(a,b)\overline{B_q(x+pa+qb)}\big\|_{U^s([h])}^{2^s}
\]
up to a constant, enlarging the $x$ range for this
nonnegative average. Take $s$ above the degrees and at
least two. Expand the cube. At fixed $x,a_\bullet$, the
product of the $B_q$ terms with their conjugations has
bounded cost in $b$, on a fixed product list of the same
maximum degree. Apply \eqref{eq:direct} in $b$ and H\"older.
The resulting bound is a fixed positive power of the mean
in \eqref{eq:doublecube} with $D_x$ in place of $F_x$.
Conjugations have no effect on $D_x$. Choose $\kappa$
smaller than half the final exponent before restoring the
factor $R^\kappa$. This proves \eqref{eq:two}.
\end{proof}

In particular the lemma applies after expanding the square
of a probability average over $p$ of such arrays. It also
applies on a fixed number of adjacent dyadic intervals.
The use of both directions avoids a dependence on the
number of different words in the residue classes.

\section{Changing the length of a test}\label{sec:adjoints}

We need an adjoint on a class of tests. The exact adjoint
places a large weight on a sparse set. V's conditioning of
prime progressions gives a bounded substitute. We recall
the argument, keeping the adjoint identity for all tests,
and prove a version of its norm formula in the presence of
the earlier weight $W$.

\subsection{Lengths, windows and operators}

For the next three sections let $T\to\infty$ and let $H$ be
a power of two. Use a base point $Z$ with
\begin{equation}\label{eq:sizes}
      T^{100}\le H\le\exp(T^{1/100}),\qquad
                             2^{100T}\le\sqrt{\log Z}.
\end{equation}
At level $t$ the point is $Z_t=2^t Z$ and the length is
$h_t=2^t H$ for integral $0\le t\le 5T$. By radius $s$
we mean support on $|\log_2(n/Z_t)|\le s$. All radii
will be at most $12$. For real levels used in descents
take $\lfloor 2^t H\rfloor$ as the length. We write
\[
        2\le z\le(\log\log\log T)^c,\qquad z\to\infty ,
\]
with $c>0$ sufficiently small depending on the fixed data.
The notation $\simeq$ in this section and the next denotes
error $O(e^{-c_1 z})$ for some fixed $c_1>0$. We may
decrease $c_1$ a bounded number of times, for instance on
taking square roots. The allowed costs will be at most
a fixed multiple of $e^{\sqrt z}$.

Take $T^{1/2}\le b\le T$, $P=2^b$, $e^{-z/100}\le\eta\le1$
and
\[
       \cP_b=[2^b,2^{b+\eta})\cap\{\text{primes}\},\qquad
       \ell_b=\sum_{p\in\cP_b}1/p,\qquad
       \rho_{b,p}=\frac1{p\ell_b}.
\]
Uniformly $\ell_b\asymp\eta/b$ and
$|\cP_b|\asymp\eta P/b$ by the prime number theorem with
classical remainder. For the moment use one completely
multiplicative phase $\omega$. Define
\begin{align}
   U_b C(m)&=\sum_{p\in\cP_b}\rho_{b,p}
                        \overline{\omega(p)}C(pm),\nonumber\\
   B_b A(n)&=\sum_{\substack{p\in\cP_b\\p\mid n}}\rho_{b,p}
                        \omega(p)p A(n/p),\qquad
   \nu_b(n)=\sum_{p\in\cP_b}\rho_{b,p} K_p(n).                 \label{eq:operators}
\end{align}
These are exact adjoints, $\ip{B_b A}C=\ip A{U_b C}$.
The descent $U_b$ from $t+b$ to $t$ increases the radius by
at most $\eta$ and multiplies cost by at most three, by
restriction and splitting blocks (four suffices with
rounding). We will also use $U_b A$ for a test $A$ at
level $t$ even if $t-b<0$. No cost bound at that destination
will be assumed.

\begin{prop}\label{prop:adj}
For integral $b,t$ with
\begin{equation}\label{eq:regime}
                          t\le b/2\quad\text{or}\quad t\ge2b
\end{equation}
and a test $A$ of cost $D$ at level $t$, there exists a
test $V_b A$ at level $t+b$ of cost $\le 2D$ and radius
increased by at most $2\eta$ such that
\begin{align}
       \ip{V_b A}C &\simeq\ip A{U_b C}
               &&\text{for all upper tests }C,                       \label{eq:weak}\\
             \|V_b A\|^2 &\simeq\|U_b A\|^2,\qquad
                      \|U_b A\|\le\|A\|+O(e^{-c_1 z}).                \label{eq:normlift}
\end{align}
All tests are subject to the cost and support bounds above.
Also $\|U_b C\|\le\|C\|+O(e^{-c_1z})$ for upper tests,
without \eqref{eq:regime}. If $W$ is the weight of
Section~\ref{sec:observations} with $R\le H$ and $\log R\ge z^2$,
then
\begin{equation}\label{eq:weightednorm}
                           \|U_b A\|_W^2\simeq\|U_b A\|^2 .
\end{equation}
\end{prop}

The level of $V_b$ is implicit in its argument. We can
take any choice satisfying the estimates. Two such choices
differ by $\simeq0$ in norm by testing \eqref{eq:weak}
against their difference. In this sense the lifts are linear,
by the same argument for a bounded linear combination with
a fixed number of terms. The assertion remains true on
enlarging any of the lists by a fixed finite list since
the construction below gives \eqref{eq:weak} also against
any such upper tests.

\subsection{Global approximation for a wider range of lengths}

We detail an adaptation of V, Theorem A.10. Use the full
prime dyadic interval $[P,2P)$, an integer length $h$ and
$N=Ph$, with integral $b$ as above. Suppose
\begin{equation}\label{eq:altlength}
  h\ge H,\qquad h\le P/T^9\quad\text{or}\quad h\ge P T^9,
\end{equation}
where the first inequality is required in both cases.
On $[N]$ take an average $\sum_p w_p C_p$ with nonnegative
weights of sum one and maximum at most $e^z$ times the
uniform weight on the dyadic primes. On each residue $u$
modulo $p$, the word $C_p(u+pi)$ is in the closed convex
hull of waves and zero in the variable $i$ on its range.
There is an element of the same hull in the variable $n$
on $[N]$ at $L^2$ distance at most $e^{-z}$, using probability
measure. We include here the dependence on lengths because
the hypotheses on $h$ in V involve integral powers of $P$.

In V, Parts A.II--A.III, use $H_0=\lfloor T^9\rfloor$
as the comparison parameter for the errors, and $h$ as
the actual progression length parameter denoted by $H$
there. We have
\[
 H_0^{1/20}\le\log P\le H_0^{1/5},\qquad
 \log\log P\gg\log H_0,\qquad (\log P)/h\ll H_0^{-4/5}.
\]
In Part A.II, the bounds on costs for fixed degrees are
$\exp(z^{O(1)})$, allowing fixed powers of $z$ as parameters.
In Part A.III the enlarged bounds are
$\exp(\exp(z^{O(1)}))$. Decreasing $c$, all these bounds are
$(\log H_0)^{o(1)}$ and the logarithms of the latter are
$(\log\log H_0)^{o(1)}$ for $c$ small enough.
We only need finitely many
such inequalities.

Here are the changes in the two parts of that proof.
\begin{enumerate}
\item For the global witness (V, Lemma A.9), when
$h\ge P T^9$ use the direct estimate on the progressions
and concatenate by V, Lemma A.8. The errors are the reciprocal
number of primes and $P^2/N=P/h\le T^{-9}$. When $h\le P/T^9$,
use the second proof there with auxiliary primes of size
$J=\lfloor\delta h/(20K)\rfloor$, where $\delta$ is the
local correlation and $K$ is the auxiliary cube interval
length. Both $\delta^{-1}$ and $K$ are at most
$\exp(z^{O(1)})$. In the interchange of the two steps the
length $M'=\lceil N/J\rceil$ satisfies
$20KP\le M'\le P\exp(z^{O(1)})$. Thus the replacement of
primes by a sieve in the proof of V, Lemma A.9,
uses the same estimates. In detail, the loss $O(M'/P)$
is absorbed by choosing $w$ of size $\exp(z^{O(1)})$ in
the bound $O_s((\log\log P)^{-c_s}+w^{-c_s})$ for
\eqref{eq:sieve} on $[P,2P)$, for the fixed order used
there. The density of the auxiliary primes is sufficient
since $J=h^{1-o(1)}$, and the final concatenation error
$J^2/N$ is at most $h/P\le T^{-9}$. The degree in either
argument is bounded solely in terms of the original degree.
The quantitative inverse theorem \cite[Theorem 1.2]{LSS}
therefore gives the same witness conclusion.
\item V, Lemma A.6 on recurrence along primes applies at
tolerances $Qh^{-j}\le h^{-1/2}$ for the admissible bounds
$Q$ and $j\ge1$ used in V, Lemma A.11. The proof of the
recurrence only uses the upper bound on tolerance,
the prime uniformity estimate just given, and the prime
number theorem on a controlled number of subintervals.
The change from a coefficient bound on the progression to
one on the whole block uses $P^jh^j=N^j$. In V, Lemma A.12
the large sieve bound for a zero-dimensional kernel is
$O((\log P)/P+(\log P)/h)$, with an additional relative
normalization error $O(1/h)$. The remaining steps use the
factorization at lengths comparable to $h$ and the
polynomial rescalings between $h$ and $N$. Both lengths
exceed the required admissible bounds. None of these
steps uses the divisibility of $h$ by $P$.
\end{enumerate}
With these changes the convex separation in V, proof of
Theorem A.10, gives the asserted approximation. We return
to this last step in Section~\ref{sec:crossing} when we
require a restriction on consecutive words.

\subsection{Conditioning on prime rows}

\begin{proof}[Proof of Proposition~\ref{prop:adj}]
Write $h=h_t$, $N=Ph$, $m_b=|\cP_b|$. The two cases
of \eqref{eq:regime} give $h\le P^{0.51}$ and $h\ge P^2$
respectively for large $T$. Thus \eqref{eq:altlength} holds.
For $p\in\cP_b$ denote the summand in $B_b A$ before
weighting by $B_p^*$. The identity behind the norm calculation
is
\begin{equation}\label{eq:off}
           \ip{B_p^*}{B_q^*}
      =\omega(p)\overline{\omega(q)}
                  \sum_{m\ge1}A(qm)\overline{A(pm)}/m
                       \qquad(p\ne q).
\end{equation}
The right side is a term of $\|U_b A\|^2$. The corresponding
left side on the diagonal would generally be too large.

Use upper blocks $u+[N]$ meeting the image window, of
radius increased by $\eta$. Sample block starts with probabilities
proportional to $N/u$. We can assume the radius bound is at
least one, so the sum of these masses is bounded above and below.
Freezing $1/n$ at $1/u$ costs $Z^{-1+o(1)}$ even on multiplying
by any fixed number of the weights here. The lengths are
$Z^{o(1)}$ and so is the product of all primes in the bands by
\eqref{eq:sizes}. The block length is a power of two, coprime
to these primes. Hence the residues of $u$ have joint density
$1+O(Z^{-1+o(1)})$ against independent uniforms, by counting
in classes with partial summation. The same holds after
fixing the residues for $W$ if it is used, since $R\le H$
and $H<P/2$.

At each prime the label $Y_p$ consists of
\[
        u_p=-u\bmod p\in[p],\qquad
        a_p(i)=\omega(p) A((u+u_p)/p+i)
                    \quad(0\le i<\lceil N/p\rceil).
\]
Thus $B_p^*(u+x)=p\ind_{x\equiv u_p\bmod p}a_p(\lfloor x/p\rfloor)$.
The word has cost $\le2D$ on its index range, by splitting
at a lower boundary. Round these words in supremum norm
to $T^{-2}$, preserving this cost. The entropy of each
label in nats is at most $D_0=T^8$. Indeed for a convex
combination with scale $2D$ one can sample
$O((1+D)^2 T^4\log(2N))$ waves or zeros for an empirical
approximation, by Hoeffding's inequality at all positions.
A wave net at mesh $T^{-3}/(1+D)$ has log cardinality
$O(\log(2N)+\log T)$, also for shorter rows by using a
net on $[N]$. We have $\log(2N)=O(T)$, $D=T^{o(1)}$,
and the same estimate applies to upper tests with the
allowed cost. One may first use a finite cover and then
choose representatives from the actual allowed set at
twice the mesh.

Apply V, Lemma A.4, conditionally on the old residues when
these are present. Put
\[
       A_*=1+4P^2/N,\qquad
       \epsilon_0=D_0\sqrt{A_*/m_b}+\chi_0\ll T^{-35},
\]
where $\chi_0=Z^{-1+o(1)}$ bounds the relative density error.
This uses $h\ge T^{100}$. The lemma gives a finite conditioning
label $\Omega$ and the conditional word
\begin{equation}\label{eq:cond}
       C_0(x)=\sum_{p\in\cP_b}\rho_{b,p}
          \E\big[a_p(\lfloor x/p\rfloor)
                         \mid\Omega,\,u_p=x\bmod p\big],
                   \qquad x\in[N],
\end{equation}
with zero on null events. We use the rounded words and
include the old residues in the label. Formula (A.8) of V
identifies the expected normalized square of $C_0$ with
the expected sum of the off-diagonal pairings of the
weighted rows, to error $O(D^2\epsilon_0^{1/4})$.
Formula (A.9) identifies the expected pairing of $C_0$
against a test word with that of the row average against
the same test, to error $O(D\|C\|_\infty\sqrt{\epsilon_0})$
for any word of conditional entropy $\le D_0$.
We can round any upper test before this comparison,
even one specified after choosing $\Omega$.
The errors from all roundings are $O(T^{-2+o(1)})$,
by the bounded normalized mass of a single row and of
the expected product of two distinct rows under the initial
residue law. They involve no estimate on
the diagonal of $\|B_b A\|^2$.

Restore harmonic weight, using $C_0$ in block coordinates
and zero elsewhere. By \eqref{eq:off} the terms omitted from
$\|U_b A\|^2$ cost $O(D^2/m_b)$ since each diagonal before
weighting is $O(D^2)$. We get
\begin{equation}\label{eq:C0}
       \|C_0\|^2\simeq\|U_b A\|^2,\qquad
           \ip{C_0}C\simeq\ip{B_b A}C .
\end{equation}
For the passage back to the test class, use the preceding
subsection on each block and label, since each row of
$C_0/(2D)$ is an average of cost one and the density of
$\rho_{b,p}$ on the full prime band is $O(1/\eta)\le e^z$.
Use zero when $D=0$. This gives $V_b A$ of cost at most
$2D$ with $\|C_0-V_b A\|\ll D e^{-z}$. The extra radius
due to whole blocks is $O(H/Z)=o(\eta)$. This proves
\eqref{eq:weak} and the first part of \eqref{eq:normlift}.

For any upper test $C$, Jensen gives
\[
                 \|U_b C\|^2\le\sum_n\nu_b(n)|C(n)|^2/n
                                  \simeq\|C\|^2.
\]
For the last comparison use (A.10) of V, Lemma A.4,
on the upper window, rounding the test as before. Equivalently
use the independent residue model and Hoeffding on nets for
products of two waves. The mass of a single row on the
block is at most $1+p/N$. This part does not require
\eqref{eq:regime}. Now use \eqref{eq:weak} with $C=V_b A$
and the upper contraction. It gives
$\|V_b A\|^2\le\|A\|\|V_b A\|+O(e^{-c_1 z})$. This proves
the remaining bound in \eqref{eq:normlift} after decreasing
$c_1$.

\subsect{The weighted calculation}
We use the \emph{same} $C_0$ before global approximation.
In (A.8) of V the $x$-average can include a deterministic
weight between zero and $T$ at an additional factor $T$
in the error. Here the weight is deterministic on fixing
the old residues. To check the assertion, in the proof
of that formula all comparisons of joint laws of two
distinct labels use the pointwise majorant for the absolute
pairing
\[
             (2D)^2\,\frac1N\sum_{x\in[N]}
                 p\ind_{x\equiv u_p\bmod p}
                 q\ind_{x\equiv u_q\bmod q}.
\]
Divide the new weight by $T$ first and use exactly this
majorant, including in the estimate using the squared
Hellinger distance. The diagonal of the conditional
means is bounded directly in the same way.

Use $\min(W,T)$. The change from $W$ costs $O_B(T^{-B})$
for every fixed $B$ by \eqref{eq:momW}, $\log R\le T^{1/100}$
and the size of $D$. For $C_0$ use $|C_0|\le2D$. For the
distinct rows use that at each position the expectation
of the product of their marks is $1+O(Z^{-1+o(1)})$ even
given the old residues. The rounded errors still cost
$O(T^{-1+o(1)})$. In \eqref{eq:off} we now have an extra
factor $W(pqm)=W(m)$. The omitted diagonal in the norm
of $U_b A$ has the same $O(D^2/m_b)$ bound by the bounded
mass of $W$ on these windows. Hence
\[
                     \|U_b A\|_W^2\simeq\|C_0\|_W^2 .
\]
The conditional word in \eqref{eq:cond}, on each residue,
has cost at most $2D$ in the progression index. Apply
Lemma~\ref{lem:grid} to each pair in the square of $C_0$
over the full window. Its hypotheses on lengths hold
by \eqref{eq:sizes}. Since $\log R\ge z^2$ the error
$O(D^2 R^{-c})$ is admissible. We have
$\|C_0\|_W^2\simeq\|C_0\|^2$, which with \eqref{eq:C0}
proves \eqref{eq:weightednorm}.
\end{proof}

\section{Two prime bands and a restriction on the cuts}\label{sec:crossing}

We will use two properties of the lift. The first allows a
descent to pass a lift on another band. The second allows
arbitrarily many lifts without enlarging the list of test
functions or the cost.

\subsection{Commutation in norm}

\begin{lem}\label{lem:cross}
Let $i,k$ index disjoint bands, $2i\le k$. In the notation of
Section~\ref{sec:adjoints} let $A$ be a test at $t+i$ and $C$
a test at $t+k$. Suppose all lifts in the relevant formula
satisfy \eqref{eq:regime}. Then
\begin{align}
       \ip{V_k A}{V_i C}&\simeq\ip{U_i A}{U_k C},                  \label{eq:cross}\\
       U_k V_i C&\simeq V_i U_k C,\qquad
       U_i V_k A\simeq V_k U_i A                                  \label{eq:commute}
\end{align}
where the second line is in norm. Also $V_i V_k\simeq V_k V_i$
in norm on tests at $t$ for which the lifts are allowed.
\end{lem}

\begin{proof}
On blocks of length $N=2^{t+i+k}H$ consider the rows for
$B_k A$ and $B_i C$ together. Use a common upper window
covering the two image windows. For a prime $p$ of one
band and $q$ of the other the normalized intersection has
the deterministic bound
\begin{equation}\label{eq:intersection}
 \frac1N\sum_{x\in[N]}p\ind_{x\equiv u_p\bmod p}
                         q\ind_{x\equiv u_q\bmod q}
                  \le1+pq/N\le1+4/h_t .
\end{equation}
The cardinalities of the bands can be very different.
This estimate for pairs from different bands allows one
conditioning label to serve for both. In particular no
comparison of pairs \emph{within} either band is required
in this calculation.

Use the rounded labels of the preceding proof. Give each
band mass $1/2$ with its own conditional weights, writing
$\rho_p$ for the resulting weights on the union. Put
$m=\min(|\cP_i|,|\cP_k|)$, so $\rho_p\ll1/m$. As in V,
Lemma A.4, minimize
\[
             \sum_p\rho_p\cH(Y_p\mid\Omega)
                             +m^{-1/2}\cH(\Omega)
\]
over partitions of the finite set of block starts, where
$\cH$ denotes entropy. Comparison with the trivial partition
and with the refinement by any label $L$ gives
\begin{equation}\label{eq:info}
      \cH(\Omega)\le D_0\sqrt m,\qquad
      \sum_p\rho_p I(Y_p;L\mid\Omega)
                \le m^{-1/2}\cH(L\mid\Omega).
\end{equation}
Here $I$ denotes conditional mutual information. The average
relative entropy of the conditional laws of $u_p$ from
the uniform laws, with these weights, is
$O(D_0/\sqrt m+Z^{-1+o(1)})$. In fact the unweighted sum
is at most the joint entropy deficit by conditional
subadditivity. The initial deficit is $O(Z^{-1+o(1)})$
by the density bound, and conditioning adds at most
$\cH(\Omega)$.

Take $L=Y_q$ in \eqref{eq:info} and average over the
opposite band. By Pinsker's inequality the mean total
variation cost of making the two labels conditionally
independent and making both residues uniform is
$O(\sqrt{D_0}m^{-1/4}+Z^{-1/2+o(1)})$. Keep the conditional
word laws given $\Omega$ and each residue, with zero at
null events. By \eqref{eq:intersection} the error in the
cross pairing is at most this cost times a constant times
the product of the test costs. Under this new law the
two conditional means are exactly of the form
\eqref{eq:cond}. Denote them by $D_k,D_i$ in upper block
coordinates. We obtain
\[
                    \ip{B_k A}{B_i C}\simeq\ip{D_k}{D_i}.
\]
Each mean separately satisfies \eqref{eq:weak} in place
of the corresponding lift. Indeed use \eqref{eq:info}
with $L$ the rounded upper test and the mass bound for
one row. Global approximation gives actual tests of the
prescribed costs within $\simeq0$ in norm of the two means.
For each family the comparison length in
\eqref{eq:altlength} is its own lower block length,
by \eqref{eq:regime}. Uniqueness in norm from \eqref{eq:weak}
identifies these tests with $V_k A,V_i C$ at the same
precision. All support windows in this argument may be
enlarged to a common fixed radius within the working
bounds.

Finally $n=pqm$ gives
$\ip{B_k A}{B_i C}=\ip{U_i A}{U_k C}$ exactly, proving
\eqref{eq:cross}. By \eqref{eq:weak} the two sides of
\eqref{eq:cross} are, up to the stated error, the pairings
of $A$ with $U_k V_i C$ and $V_i U_k C$. Test against
the difference to get the first identity in
\eqref{eq:commute}, then interchange the roles to get the
other one. For two lifts use \eqref{eq:weak} twice against
an upper test and the exact commutation of descents.
Again test against the difference.
\end{proof}

\subsection{Keeping the same cost}

A loss of even a factor two per lift would be problematic.
This is because the first length $R$ may have to grow
arbitrarily slowly compared with $\log y$.
We use a smaller class preserved by a suitable choice of
the lift.

On the real line take a partition into intervals with
successive boundary points spaced at least $h$ apart.
On the integers in each interval choose a single wave or
zero. The interval cut in the definition of a wave is free
and need not satisfy a spacing condition. Restriction of
the whole test to a window is allowed, by intersecting these
cuts with the window. Take the closed convex hull of the
resulting tests on the working window, with zero extension.
Call this class $\cA_h$. Its members have aligned cost at
most two.

\begin{lem}\label{lem:space}
For $A\in D\cA_{h_t}$ we may take $V_b A\in D\cA_{h_{t+b}}$
in \eqref{eq:weak}--\eqref{eq:normlift}, with the same
radius allowance. Moreover any succession of descents
from $D\cA_{h_{t'}}$ to level $t$ with total width at
most one has aligned cost at most $4D$ there.
\end{lem}

\begin{proof}
The last assertion follows by fixing the prime at each
descent. A block of length $h_t$ is read through one
multiple of size at most $2\cdot 2^{t'-t}$. It meets at
most four pieces. Affine restriction and convexity give the
claim. The same applies with an arbitrary positive integral
multiple in that size range.

We prove the first assertion. By rescaling take $D=1$,
retaining an exponentially small error as above. Use
upper blocks of length
\[
                   N=M_0 P h,\qquad h=h_t,\qquad
             e^{z/10}\le M_0<2e^{z/10},
\]
where $M_0$ is a power of two. The arguments of
Section~\ref{sec:adjoints} up to \eqref{eq:C0} apply.
Indeed each sample from the defining mixture of $A$
uses at most $M_0+2$ pieces on each such row. In the net
argument we can record all the cuts and values on each
piece with an additional factor $O(M_0+2)$ in log size.
Only the restrictions to the row are needed in this count.
Choose representatives in the allowed class so the rounded
words retain the description. The upper test against which
we check \eqref{eq:weak} uses $M_0$ aligned blocks and
satisfies the same entropy bound $T^8$. The two length
alternatives continue to hold with $M_0h$ in place of $h$.

On each residue $u_p$, the word of a single sample comes
from a partition which can be extended to the full upper
block with separations at least $Ph$. Indeed the affine
map from the lower variable to the upper one has slope
$p\ge P$. Extend each interval cut inside its transported
piece with the same restriction to the row. A closed
mixture preserves this description as a mixture. Thus
$C_0$ is an average over primes of local mixtures of
these partitioned words. We claim it can be approximated,
in normalized $L^2([N])$ to $e^{-z}$, by a closed convex
combination of global words on partitions obeying these
same separations within the block. No spacing from the
block endpoints is imposed yet.

Here are the details of the convex approximation. They
adapt the final step of V, Theorem A.10. Let $C'$ be any
candidate in the indicated closed convex set. For
$R'=C_0-C'$ of norm greater than $e^{-z}$, test $R'/2$
against $R'/((e^z+1)(M_0+2))$. The latter is a uniform
prime average of local mixtures of cost at most one,
as in V, (A.17), since a global partition also restricts
to at most $M_0+2$ waves. The inner product is at least
$e^{-O(z)}$. The witness argument of
Section~\ref{sec:adjoints} therefore gives a word of fixed
bounded degree, dimension at most $z^A$, complexity and
Lipschitz bound at most $e^{z^A}$, bounded by one, with real
pairing against $R'$ at least $\tau=e^{-z^A}$ for a fixed
$A$. Include constant phases. If the desired approximation
does not exist, real convex minimax yields a mixture $Y$
of these witnesses with
\begin{equation}\label{eq:sep}
           \Re\ip{C_0}Y_{[N]}
             \ \ge\ \sup_{C'}\Re\ip{C'}Y_{[N]}+\tau/2 ,
\end{equation}
where the subscript in this display denotes counting
probability. As in V one may sample $O(\tau^{-2})$
witnesses for this mixture by the mean square estimate,
starting with a margin arbitrarily close to $\tau$.
Realize $Y$ on their product nilmanifold. The dimensions
are now $\le\exp(z^{O(1)})$, within the bounds in Part A.III.

Apply V, Lemma A.12, to the projection from the product
of this witness space with one original space onto the
witness space. Its kernel has the original fixed dimension.
For each nonexceptional pair of prime and residue, the
comparison is simultaneous for all local orbits and all
interval cuts. For a piece with extended cut $I'$ use the
family of observables
\[
                     \ind_{I'}(n)\overline{Y_0(x)} F(y)
\]
where $Y_0$ is the witness observable. The local orbit
projects to the restriction of the fixed witness orbit.
Every global lift has that fixed first coordinate, and a
polynomial on the original filtration in its second
coordinate. Therefore the pairing on this piece, normalized
on the entire row, is at most that of a global wave with
the \emph{same} cut, normalized on the entire block, plus
$\tau/(20(M_0+2))$. Use a near supremum in the comparison.
All pieces use the same orbit on the witness space.
The exceptional set works for the entire family of
cuts, and we take its union over just the fixed list
of original spaces. Thus we may do this separately for
all the pieces of the given row and assemble the global
waves on the transported partition. This is an
allowed global candidate. No additional cut is needed
between the pieces. We have total error at most $\tau/20$
on every such row, also for mixtures. The exceptional
fraction, weighted by prime weights and the lengths of
the rows divided by $N$, can be made at most $\tau/20$
by V, Lemma A.12, since the density relative to uniform
primes and uniform residues is at most $2e^z$. These
precisions are admissible in the estimates just verified.
Averaging contradicts \eqref{eq:sep} and proves the claim.

Finally set the first and last $Ph$ positions of each
large block to zero. Keep only partition boundaries in
the intervening part, add the block endpoints as boundaries,
and extend the two extreme pieces with zero in the
discarded strips by their free cuts. The successive
boundaries are now spaced by at least $Ph$, including
across blocks. The mixtures on separate blocks combine
by taking product probabilities. This trimming costs
$O(M_0^{-1/2})$ in harmonic norm on the whole window.
It takes place after \eqref{eq:C0}, where the tests in
the pairing are bounded by their costs. The estimate
survives rescaling and the support allowance is unchanged
since $M_0 H/Z=o(\eta)$.
\end{proof}

\section{Preservation of the pairing in both directions}\label{sec:transport}

For $|f|\le1$ suppose $f(pn)=\omega(p)f(n)$ for all primes
in the bands used below. Write
\[
              F_t(A)=\ip{fW}A
\]
on tests at level $t$, with $W$ as before or $W=1$.
Use $R\le H$. The same $f$ and $W$ are used at all levels.
For example $F_0(U_i C)=F_i(\nu_i C)$ exactly by substitution.
We want to delete the mark $\nu_i$ when the \emph{level}
also depends on $i$. A direct average at a fixed level
does not do this.

\subsection{A two-sided estimate}

We give explicit margins to allow the estimate to be iterated.
The large exponents separate four bounds used below, for
normalizing $W$, controlling the errors in the lifts,
sampling bands and enlarging the cost of a test. They
give no rate of convergence in Theorem~\ref{thm:main}.
Take a parameter $a_2\to\infty$ so slow that $a_2^{100000}$
is allowed as $z$ in Section~\ref{sec:adjoints}. Put
$\eta=a_2^{-50000}$. Use three intervals of integers
$\cI,[J,2J],\cK$ contained in $[2T^{1/2},T/2]$ with
\begin{align}
        \max\cI&\le J e^{-a_2^{60000}},\qquad
        2J\le(\min\cK)e^{-a_2^{60000}},\nonumber\\
        \min\left(\sum_{i\in\cI}1/i,\sum_{k\in\cK}1/k\right)
                       &\ge e^{a_2^{60000}}.                   \label{eq:masses}
\end{align}
In this section $i,j,k$ are level indices. Draw $i,k$
with probabilities proportional to $1/i,1/k$ on their
respective intervals and $j$ uniformly on $[J,2J]$,
independently.

\begin{prop}\label{prop:transport}
Except for a set of $i$ of probability $o(1)$ we have
\begin{equation}\label{eq:both}
            F_0(U_i C)=F_i(C)+O(1/a_2),\qquad
            F_i(V_i A)=F_0(A)+O(1/a_2)
\end{equation}
for all tests $A,C$ of bounded cost and radius at most
three at levels $0,i$ respectively. The bounds on costs
and the finite lists are fixed in advance. A fixed finite
collection of arrays, phases, weights and lists can use
the same $i$. The lift in Lemma~\ref{lem:space} is allowed.
\end{prop}

We prove the result in four steps. A fixed-level estimate
compares descents coming from the same upper level. At a
random intermediate level, least squares models represent
the pairing and are compatible with one descent. The
commutation formulas then give both assertions on tests
which themselves come from a much higher level. Finally
we extend them to all tests by a decrease of squared norm.

\subsection{Fixed-level estimates}

Set $w=a_2$ if $W=1$ or $\log R\ge a_2^{300}$. Otherwise
put $w=a_2^{500}$ and for the proof replace the pair $(f,W)$
by $(fW/a_2^{151},1)$. The new array obeys the same dilation
law on these bands and has bounded harmonic $L^2$ norm on
all windows used, by the sharper second-moment bound
$\int W^2\ll1+\log R$ from the calculation in
\eqref{eq:momW}. It suffices to prove the result at precision
$1/w$ for the new functional. Use $z=w^{100}$ for the lifts
and keep the notation $f,W,F_t$ during this normalization.
Thus $\eta\le w^{-100}$ and the lower bound
$\eta\ge e^{-z/100}$ holds. Whenever $W$ remains present
we have $\log R\ge w^{300}$.

For every test $D$ of cost at most $\exp(w^{40})$,
\begin{equation}\label{eq:functional}
                     |F_t(D)|\ll \|D\|+e^{-w^{45}} .
\end{equation}
In the unweighted case use Cauchy--Schwarz. Otherwise
use Cauchy--Schwarz in the measure with weight $W$.
On length $R$ blocks we can remove $W$ from $|D|^2$ at
cost $O(R^{-1/5})$ before the factors of cost, by the
argument of \eqref{eq:obs} with polynomial nets of mesh
$R^{-2}$ for products of waves. The blocks start at
multiples of $R$ and the density error is $Z^{-1+o(1)}$.
A restriction of a test on a longer block to one of these
blocks costs at most twice its original cost. These estimates
imply \eqref{eq:functional}. We also have this bound with
$U_b D$ in place of $D$ at level $t-b$ whenever the lift
from $t$ by $b$ is allowed, by \eqref{eq:weightednorm}.
This includes $t-b<0$, with $F_{t-b}$ denoting just the
pairing on that window.

For fixed $t$ and a random band $b$ from $\cI$ or $\cK$,
\begin{equation}\label{eq:deletion}
                   |F_t((\nu_b-1)D)|\le e^{-w^{45}}
\end{equation}
for all the above tests outside an event of probability
$o(w^{-40})$, uniformly in $t$. We allow a common real
translation of the band indices as long as they stay
comparable to the original ones and within
$[T^{1/2},T]$. The weights of the draw may be changed by
a bounded density factor. We give the details adapting
V, Lemma A.3.

Let $e_b$ be the supremum of the left side of
\eqref{eq:deletion} for cost one on the working window
and take maximizing tests $D_b$. The vectors
$\sqrt{\ell_b}(\nu_b-1) D_b$ have bounded norm in harmonic
measure weighted by $W$. This follows by counting multiples
of one or two primes, using independence of the old
residues, and $\sum_p\rho_{b,p}^2 p=1/\ell_b$.
For $b\ne b'$ their inner products are
$O(T^{-c_2}\sqrt{\ell_b\ell_{b'}})$ for some $c_2>0$.

To verify the latter estimate subdivide into blocks of
length $H$, even at high levels. The product of the two
tests has bounded cost on the blocks in a fixed product
list. For a block start $u$ the new residues are jointly
uniform and independent up to relative error $Z^{-1+o(1)}$
even given the old residues. Truncate $W$ at $T$. By
\eqref{eq:momW} and independence the tail costs
$O_B(T^{-B})$ for any fixed $B$, including with one or two
distinct positive marks. Let $B_b(x)$ be the number of
primes in $\cP_b$ with $-u\equiv x\bmod p$, $x\in[H]$.
Thus the mark is $B_b(x)/\ell_b$. Every prime contributes
at most one point, since $p>H$. In the independent model
$\E B_b(x)=\ell_b$. Outside probability $O((HT)^{-20})$
the total count is at most $2H\ell_b$ and the maximum
multiplicity is $\le100(\log(2H)+\log T)$ by Bernoulli
tail estimates.

For a fixed wave and fixed old residues, compare the average
on the block with and without one mark, or condition on
the first band and compare with and without the other.
The independent summands per prime for the two comparisons
are bounded respectively by
\[
               \frac{T}{H\ell_b},\qquad
               \frac{100T(\log(2H)+\log T)}{H\ell_b\ell_{b'}} .
\]
The sum of expectations of their positive majorants is
at most $2T$. Thus the total variance is bounded by $2T$
times the corresponding bound. At tolerance $T^{-1}$,
Bernstein's inequality absorbs wave nets with log cardinality
$O(\log(2H)+\log T)$ since $H\ge T^{100}$ and
$\ell_b,\ell_{b'}\gg T^{-2}$. The discarded events have
negligible contribution by Cauchy--Schwarz and the second
moments of the two mark masses, which are at most polynomial
in $T$ by independence and the Bernoulli estimates at
one position. Use a net of mesh $H^{-2}$ and pass to
mixtures. Expanding the two centered marks now gives
the asserted inner product bound.

The Gram matrix bound, pairing these vectors with $f$
in the weighted space, gives
\begin{equation}\label{eq:gram}
             \sum_b\ell_b e_b^2
                   \ll 1+T^{-c_2}\sum_b\ell_b .
\end{equation}
Indeed the off-diagonal quadratic form is bounded by
Cauchy--Schwarz with the vector $(\sqrt{\ell_b})_b$.
Here $\sum_b\ell_b\gg\eta e^{a_2^{60000}}$, so
\eqref{eq:deletion} follows even after the cost factor,
since $w\le a_2^{500}$. This proof used only disjointness
and the stated sizes of the bands.

For two disjoint bands with $t+b=t'+b'$, and $C$ on
that common higher level, we consequently have
\begin{equation}\label{eq:match}
              F_t(U_b C)\simeq F_{t'}(U_{b'}C)
\end{equation}
provided \eqref{eq:deletion} holds for $b'$ at $t$ and
$b$ at $t'$. Indeed before deletion both sides with their
respective extra marks equal $F_{t+b}(\nu_b\nu_{b'} C)$
by the dilation identity and invariance of $W$. Here and
in the rest of this section $\simeq$ allows an error
$O(e^{-w^{42}})$, with test costs below the bound in
\eqref{eq:functional} also after any fixed number of
operations used in the comparison.

\subsection{Compatibility at two intermediate levels}

For a cost bound $L$ and radius $s$ set
\[
 E_t(L,s)=\max_{D}\big\{2\Re F_t(D)-\|D\|^2\big\},\qquad
 G_t=\text{the corresponding maximizer}.
\]
Here $D$ ranges over the compact convex set of tests of
cost at most $L$ and radius at most $s$ at level $t$.
This temporary notation for maximizers does not refer to
the observations of Section~\ref{sec:observations}. We use
one fixed list throughout these comparisons, enlarged at
the outset to include all needed lists. The energy and norm
of the maximizer are bounded by \eqref{eq:functional} for
$\log L\le2w^{35}$. By moving from a maximum a small
fraction of the way towards any other point of this set,
one sees that the deficit from the maximum is at least
the squared distance to the maximizer.

Draw $\log L$ uniformly from $[w^4,w^{35}]$ and $s$ uniformly
from $[5,6]$, independently of the indices and one another.
For $t=j,j+i$ the increments
\[
                      E_t(4L,s+\eta)-E_t(L,s)
\]
have mean $O(w^{-35}+\eta)$, by monotonicity, boundedness
and translation of these two intervals. The signed mean
of $E_j(L,s)-E_{j+i}(L,s)$ is $O(\max\cI/J)$ by translation
of the interval for $j$.

Also \eqref{eq:deletion} for $b=i$ at level $j+i$
fails with probability $o(w^{-40})$. In fact at fixed
$i$ we can replace the law of $j+i$ by that of $j$ with
a total variation error $O(i/J)$ and then apply the fixed-level
estimate. Thus, except on this event,
\[
                       F_j(U_i D)\simeq F_{j+i}(D).
\]
Taking $D=G_{j+i}$, the contraction on descent shows that
the value attained by $U_i G_{j+i}$ in the enlarged ball
at $j$ is at least $E_{j+i}(L,s)-O(e^{-w^{42}})$.
Consequently the mean of the positive part of
$E_j(4L,s+\eta)-E_{j+i}(L,s)$ is
$O(w^{-35}+\eta+\max\cI/J)+o(w^{-40})$ by the signed
mean estimate. With probability $1-o(1)$ all three positive
increments are at most $w^{-20}$. Compare $G_j$ and
$U_i G_{j+i}$ with the maximizer on the enlarged ball at
$j$ to obtain
\begin{equation}\label{eq:compatible}
                       \|U_i G_{j+i}-G_j\|\le 3w^{-10}.
\end{equation}
Moreover on both levels $t=j,j+i$, uniformly for tests
$D$ of bounded norm, cost at most $\exp(2w^3)$ and radius
at most four,
\begin{equation}\label{eq:represent}
                   F_t(D)=\ip{G_t}D+O(w^{-10}).
\end{equation}
Indeed one may add $w^{-10}D$ with any constant phase to
$G_t$ in the enlarged ball. Expanding the square and using
the $w^{-20}$ increment gives this estimate.

\subsection{Tests from a higher level}

Fix choices satisfying these conditions and the deletions
for both comparisons
\begin{equation}\label{eq:pairmatch}
     F_0(U_k D)\simeq F_j(U_{k-j}D),\qquad
     F_i(U_k D')\simeq F_{j+i}(U_{k-j}D').
\end{equation}
In addition require \eqref{eq:deletion} for $b=k$ at
$0,i$. This still costs probability $o(1)$, since at
fixed $i,j$ the bands $k,k-j$ are disjoint and vary over
lists to which \eqref{eq:gram} applies separately.
All the choices can be made simultaneously for the finite
collection of arrays. The projection of the good event
onto $i$ has probability $1-o(1)$.

Define the two errors
\[
       \cL_i(C)=F_0(U_i C)-F_i(C),\qquad
       \cM_i(A)=F_i(V_i A)-F_0(A).
\]
The latter is additive up to $\simeq0$ by \eqref{eq:weak}
and \eqref{eq:functional}. All lifts below occur in
\eqref{eq:regime}. For the large band $k$ or $k-j$,
the starting levels among $0,i,j,j+i$ are at most
half the band index. For band $i$ the other starting
levels besides zero are at least $2i$.

For $C'$ at $k+i$, of cost $\le\exp(w^3)$, bounded norm
and radius at most $7/2$, we have
\begin{align*}
 F_0(U_i U_k C')&=F_0(U_k U_i C')\simeq F_j(U_{k-j} U_i C')\\
                &=F_j(U_i U_{k-j} C')\simeq F_{j+i}(U_{k-j} C')
                  \simeq F_i(U_k C').
\end{align*}
This proves $\cL_i(U_k C')\simeq0$. For $A'$ at level $k$
with the same bounds we have
\begin{align*}
   F_i(V_i U_k A')&\simeq F_i(U_k V_i A')
                        \simeq F_{j+i}(U_{k-j} V_i A')\\
                  &\simeq F_{j+i}(V_i U_{k-j} A')\\
                  &=\ip{U_i G_{j+i}}{U_{k-j} A'}+O(w^{-10})\\
                  &=F_j(U_{k-j} A')+O(w^{-10})
                   =F_0(U_k A')+O(w^{-10}).
\end{align*}
The first two lines use Lemma~\ref{lem:cross} at base
levels zero and $j$, together with \eqref{eq:pairmatch}.
The last two use \eqref{eq:represent}, weak adjunction,
\eqref{eq:compatible} and contraction. This proves
$\cM_i(U_k A')=O(w^{-10})$.

\subsection{Decreasing the norm}

For a test $D$ of cost at most $\exp(w^3)$ and radius at
most $7/2$, at the appropriate level for either error
$\cE=\cL_i$ or $\cM_i$, we claim
\begin{equation}\label{eq:control}
                  |\cE(D)|\ll\|U_k D\|+e^{-w^{41}} .
\end{equation}
Indeed $F_t(D)\simeq F_{t-k}(U_k D)$ by substitution and
\eqref{eq:deletion}, and we have \eqref{eq:functional} for
this possibly unstructured argument. For the other term
of $\cL_i$ use the same argument on $U_i D$ and then
\begin{equation*}
      \|U_k U_i D\|\simeq\|V_k U_i D\|
          \simeq\|U_i V_k D\|\le\|U_k D\|+O(e^{-w^{42}}).
\end{equation*}
For $\cM_i$ use it on $V_i D$ and apply
\begin{equation*}
      \|U_k V_i D\|\simeq\|V_k V_i D\|
            \simeq\|V_i V_k D\|\le\|U_k D\|+O(e^{-w^{42}}).
\end{equation*}
These are \eqref{eq:normlift} and Lemma~\ref{lem:cross}.
This step uses control of the norm on descent even when
the natural block length at the destination would be less
than one.

Suppose either error exceeds $1/w$ on an initial test of
bounded cost and radius at most three. Iterate
\[
                           D\ \longleftarrow\ D-U_k V_k D.
\]
By \eqref{eq:weak}, \eqref{eq:normlift} and contraction,
the squared norm decreases by at least
$\|U_k D\|^2-O(e^{-w^{42}})$. The change of the error
functional is $O(w^{-10})$ by the preceding subsection
with $V_k D$ as the higher test. For any fixed $C_2$,
during $\lceil C_2 w^2\rceil$ steps the cost increases
by at most a factor seven per step, and the radius by
at most $3\eta$ per step. Thus even the higher tests
are within the required cost and radius bounds and have
bounded norms. Throughout these steps the error remains
at least $1/(2w)$ in modulus, hence the squared norm
decreases by $\gg w^{-2}$ at each step by
\eqref{eq:control}. A sufficiently large $C_2$ gives a
contradiction. Restoring the normalization of $f$ in the
case $w=a_2^{500}$ proves Proposition~\ref{prop:transport}.

\section{One approximation for several laws of divisors}\label{sec:chain}

We return to the arrays \eqref{eq:law} and the lower bound
\eqref{eq:c}, keeping the first length chosen in
Section~\ref{sec:observations}. Put
\begin{equation}\label{eq:Tstar}
            T_*=(\log y)/1000,\qquad U=T_*/D_*^{10},
\end{equation}
with $D_*\to\infty$, $D_*=T_*^{o(1)}$ and
$\log D_*=o(B_X)$. These choices satisfy \eqref{eq:budget}.
Consider any fixed finite list of laws $\mu$ on integers
$d\le e^U$ supported on prime factors greater than $2R$
and with $\Gr(\mu)=1+o(1)$. They can depend on the arrays.

The following statement uses one final band of positive
limiting width. This is needed because the prime replacement
in Section~\ref{sec:divisors} will be used without any
quantitative dependence on the precision of the tests.

\begin{prop}\label{prop:chain}
For each fixed $\eps>0$ we can choose a small fixed
$\delta>0$ and $\delta'\to\delta$. Partition the logarithms
to base two into cells $[t,t+\delta')$, where
$t\in\theta+\delta'\Z$ with any common origin
$0\le\theta<\delta'$. The laws above may be specified
after this choice. There are an integer $i$, a power
of two $H$, and a law of $Q$, all common to the list,
such that with $N=2^i$,
\begin{align}
   & T_*/D_*^8\le i\le T_*/D_*^7,\qquad
        T_*^{100}\le H\le\exp(T_*^{1/1000}),\qquad Q\asymp H .
                                                              \label{eq:endlevels}
\end{align}
All prime factors of $Q$ are at most $y$ and coprime to $M$.
Draw $d$ with any one of the laws independently of $Q$.
If $\log_2 d\in[t,t+\delta')$, take a prime $p$ in
\begin{equation}\label{eq:pband}
                         [2^{i-t},2^{i-t+\delta'})
\end{equation}
with probabilities proportional to $1/p$, independently
given the cell. There exist common tests $C_j$ bounded by
one, of bounded aligned cost at length $HN$ from a fixed
list, and numbers $c(Q)$ with $|c(Q)|\le2$,
$\E_Q|c(Q)|\ge c_0/2$, such that
\begin{align}
 D_d(p;Q)&=\frac1X\sum_n a(n/X)\psi(n)
                \prod_j C_j\big(Qdp(n+h_j)\big),\nonumber\\
         \E_{Q,d,p}|D_d(p;Q)-\Phi(dp)c(Q)|
                      &\le\eps+o(1) .                            \label{eq:common}
\end{align}
\end{prop}

The complexity can depend on $\eps$. Importantly, the
tests are chosen before the cell and the prime are drawn.
The estimate in \eqref{eq:common} is an average of absolute
errors.

\subsection{A sequence of lifts}

Take $G_j$ from Section~\ref{sec:observations} at a sufficiently
large fixed precision index $a_1$. Write $\eps_1$ for
an upper bound for the limiting errors there at cost one,
as small as we please, with $\E_r|c_r|\ge 3c_0/4$ for all
large $X$. The tests $G_j$ belong to $\cA_R$. We will
use Proposition~\ref{prop:transport} with the arrays $f_j$
and the weight $W$ of the first length, and also with the
constant array one, trivial phase and no weight. Include
the product lists for squared moduli.

Start at point $HX$ with length $H=R$. While $H<T_*^{100}$
use \eqref{eq:sizes} with $Z=HX$ and
\[
                 T=\min(H^{1/200},T_*^{1/1000}).
\]
The lower bound on $H$ is immediate. The upper one follows
from the power relation in the first case and
$\log H\le100\log T_*$ in the second. The condition on $Z$
follows even at $T_*$ from $y\le(\log X)^{1/4}$. Take
\[
           \cI=[T^{0.55},T^{0.60}],\qquad J=\lceil T^{0.7}\rceil,
                 \qquad\cK=[T^{0.85},T^{0.90}]
\]
with integer indices, and $a_2=(\log\log\log T)^\gamma$
for sufficiently small fixed $\gamma>0$. The margins
\eqref{eq:masses} hold. Every prime used is $\le y$ and
eventually greater than $2R$, by the starting bound on
$R$ and the growth of $T$.

Choose one good index $i_0$ for all arrays, lift by $V_{i_0}$
as in Lemma~\ref{lem:space}, and replace $H$ by $2^{i_0}H$.
The point is multiplied by the same factor. Keep the
level index and band for the reverse operation. The
total of the errors $O(1/a_2)$ and the total of the widths
$\eta$ are $o(1)$ even if the number of steps tends to
infinity. Indeed for successive uncapped values
$\log T_{\mathrm{next}}\gg T^{0.55}$, so
$\log\log\log T_{\mathrm{next}}\gg\log\log T$.
The reciprocal powers decrease at least geometrically
once the initial value is large. A capped value occurs at
most once, since it suffices to reach $T_*^{100}$.
The final length before the last lift satisfies
\eqref{eq:endlevels}, by multiplying a length below
$T_*^{100}$ by at most $2^{T_*^{0.60/1000}}$. The support
is contained in the initial window dilated by $H/R$
and enlarged by $o(1)$ at each end in logarithmic coordinates,
in total. For this last statement use the blocks meeting
the image of the actual support interval at each step in
the construction of $V_b$, with zero elsewhere. The upper
bound on the growth of the radius holds separately at
each end.

Now use $T=T_*$ and
\[
       \cI=[T/D_*^8,T/D_*^7],\qquad
       J=\lceil T/D_*^5\rceil,\qquad
       \cK=[T/D_*^3,T/D_*^2].
\]
Take $a_2\to\infty$ sufficiently slowly that
$e^{a_2^{60000}}=o(\log D_*)$ and the previous restrictions
hold. With this last $\eta$ set
$\delta'=\eta\lfloor\delta/\eta\rfloor$. We explain below
how to take an index $i$ which is good for
\eqref{eq:both} and also allows a modified descent.
Call the resulting lifted tests $C_j$. They have modulus
at most one and belong to $\cA_{HN}$. By contraction and
the second identity of \eqref{eq:both} along the chain,
\begin{align}
        \|C_j\|&\le\|G_j\|+o(1),\nonumber\\
        \ip{f_j W}{C_j}&=\ip{f_j W}{G_j}+o(1)
                      =\|G_j\|^2+O(\eps_1)+o(1),               \label{eq:ends}
\end{align}
where the last identity uses \eqref{eq:least}. The
bounds for \eqref{eq:both} can be taken uniform throughout
the iteration since all lists, cost bounds and support
bounds have been fixed.

\subsection{Modifying the last descent}

In this subsection use levels based at $HX$ just before
the last lift. Suppress the site index and write
$\cU_d C(n)=\overline{\omega(d)}C(dn)$. We can impose,
for all the specified arrays and laws and uniformly in
upper tests of bounded cost and radius at most $5/2$,
\begin{equation}\label{eq:modify}
           \E_{d,p} F_0(\cU_d\cU_p C)
                                  =F_0(U_i C)+o(1).
\end{equation}
Here and below the functionals have their original
normalization. The prime on the left has the law
\eqref{eq:pband}, while $U_i$ uses width $\eta$.

To see this, split \eqref{eq:pband} into bands of width
$\eta$, writing $v=t-l\eta$ for the one starting at
$2^{i-t+l\eta}$, $0\le l<\delta'/\eta$. Their probabilities
are $(1+o(1))\eta/\delta'$ uniformly by the prime number
theorem, since $|t|\ll U+1=o(i)$. It suffices to average
uniformly over $l$. For fixed $l$ draw $b$ independently
and uniformly from the grid $\eta\Z$ in $[B,2B]$,
$B=T/D_*^9$. We have $|v|/B=o(1)$ and $B/i=o(1)$.
For fixed $b,d,l$, outside a set of $i$ of probability
$o(1)$, \eqref{eq:match} gives
\begin{align}
      F_0(\cU_d U_{i-v} C)
             &=F_b(\cU_d U_{i-v-b} C)+o(1)\nonumber\\
             &=F_{b+v}(K_d\, U_{i-v-b} C)+o(1).                 \label{eq:move}
\end{align}
Indeed apply the comparison to $\cU_d C$ at level $i-v$,
a test of bounded cost since $d/2^v=1+O(\delta)$.
The two disjoint bands $i-v,i-v-b$ vary by translations
of the original list as $i$ varies. The real levels use
only descents and the fixed-level bound, whose proof
used subdivisions into blocks of length $H$. The second
equality is exact apart from the previous error, by
$f(dn)=\omega(d)f(n)$ and $W(dn)=W(n)$. The extra marks
are legitimate because all primes dividing $d$ are
$\le y$ and $>2R$. The estimates are uniform in the fixed
parameters of this averaging, and still give $o(1)$
after undoing any scaling in \eqref{eq:deletion}. On
exceptional indices both sides before and after the
substitution are bounded absolutely by a constant, using
the middle expression to bound the marked term. Thus
we may estimate the absolute errors in mean over $i,b,d,l$.

For fixed $d,l$ the law of $u=b+v$ differs by $o(1)$ in
total variation from the uniform law on
$(\theta+\eta\Z)\cap[B,2B]$. This uses that $\delta'$
is an integral multiple of $\eta$. With this common law
we may average out $d$ in $K_d$ at fixed $u$. Replacing
$\E_d K_d$ by one costs at most
\[
                         O(\sqrt{\Gr(\mu)-1})+o(1)
\]
by Cauchy--Schwarz in harmonic measure with weight $W$.
Indeed on the upper window at $u$ the squared norm of
$\E_d K_d-1$ in this measure is its Haar variance
\eqref{eq:gcd} times the unmarked mass, up to $o(1)$.
The moduli to count are at most $2R e^{2U}=X^{o(1)}$,
with coefficients also $X^{o(1)}$, and the old and
new divisibility conditions are coprime. Finally
\eqref{eq:match} compares $F_u(U_{i-u}C)$ with $F_0(U_i C)$,
again except for a set of $i$ of probability $o(1)$
at fixed $u$. This proves that the mean over $i$ of the
supremum of the error in \eqref{eq:modify} tends to zero.
The supremum is allowed because all comparison estimates
hold simultaneously for the tests and all changes of
law used bounds independent of the test. We can select
one $i$ satisfying both \eqref{eq:modify} and
Proposition~\ref{prop:transport} for the finite lists.

\subsection{A single comparison of squared norms}

Let $b_0$ be the product of independent primes drawn
in the bands of the earlier lifts, with the same weights
as in the descents. Thus $b_0=(1+o(1))H/R$. Take
$m=b_0dp$ independently of the initial $r\in\cR$,
with $b_0$ independent of $d,p$. We claim that
\begin{equation}\label{eq:loss}
          \E_m\|G_j-\cU_m C_j\|^2
                         \ll\eps_1+\delta+o(1).
\end{equation}
Here $\cU_m$ uses $\omega_j$. The implied constant can
be taken independent of $\eps_1,\delta$.

Indeed the test $\E_m\cU_m C_j$ on the initial blocks
has cost at most four, by the last assertion of
Lemma~\ref{lem:space} and $dp/N=1+O(\delta)$. Its
support lies in $I_0$ enlarged at the ends by harmonic
mass $O(\delta)+o(1)$, also in measure with $W$ by
counting. Thus in the cross term we may replace $G_j$
by $f_jW$ at cost $O(\eps_1+\delta)+o(1)$ by
\eqref{eq:least}. Apply the first identity of
\eqref{eq:both} at each earlier step, then
\eqref{eq:modify} and the first identity of
\eqref{eq:both} at the last step. All the intermediate
tests have bounded cost by the same spacing argument.
At each intermediate level the support remains between
the two ends of the rescaled initial window with an
enlargement $2\delta+o(1)$ in either direction in binary
logarithms. Indeed the earlier band widths have sum $o(1)$
and $0\le\log_2(dp/N)<2\delta'$. Thus the radius
allowance in \eqref{eq:both} suffices.
We obtain $\ip{f_j W}{C_j}$ as the cross term, up to the
stated errors. For the mean square of $\cU_m C_j$ do
the same with the test $|C_j|^2$, constant array one,
trivial phases and no weight. More explicitly, each descent of this test uses no phase
and the functional with the constant array is its harmonic
sum. Thus $\E_m\|\cU_m C_j\|^2=\|C_j\|^2+o(1)$.
Now \eqref{eq:ends} gives \eqref{eq:loss}.

For each \emph{fixed} $m$ the two terms inside the norm
in \eqref{eq:loss} have bounded cost on the initial blocks.
By the same concentration used for \eqref{eq:functional}
we can insert $W$ into this norm squared with error
$o(1)$, uniformly in $m$. Substitute $u=rn$ in the
weighted measure. After translating the lower variable
by $h_j$, the resulting estimate controls the squared
differences at $r(n+h_j)$ averaged over $r,m$ and
$n\in J_X$ with weight $1/X$, since the harmonic measure
on these arguments dominates this weight up to a constant.
Use
\[
                   Q=r b_0,\qquad c(Q)=\Phi(b_0)c_r.
\]
The prime $r$ can be read from $Q$ since all subsequent
primes exceed $2R$. All the primes are eventually coprime
to $M$. Telescope the product of the disk-valued functions
and apply Cauchy--Schwarz. The error in \eqref{eq:common}
is $O_k(\sqrt{\eps_1+\delta})+o(1)$. Choosing $\eps_1$
and $\delta$ sufficiently small proves
Proposition~\ref{prop:chain}.

\section{Comparing the divisors on a common prime band}\label{sec:divisors}

We now prove Proposition~\ref{prop:compare}. Fix a law of
$r,r'$ as there. From now on $r$ denotes a moving divisor,
with the prime of the first length already included in $Q$.
We introduce one more divisor $s$, drawn among primes.
It will allow us to compare the two dilations without a
uniform equidistribution theorem for all possible ratios
$r'/r$.

\subsection{A third divisor}

Use $\eps,\delta,\delta'$ from Proposition~\ref{prop:chain}.
By \eqref{eq:close} one can choose the origin $\theta$ so
that $\log_2 r,\log_2 r'$ lie in the same cell except with
probability $o(1)$. Indeed for a uniform origin the probability
of separation is bounded by the mean of
$\min(1,|\log_2(r'/r)|/\delta')$. Discard the failures and
the cells meeting $[1,4R]$ in the original variable.
The latter have probability $o(1)$ since $r\to\infty$
in probability, $r>1$ implies $r>2R$, and the log intervals
meeting $[2R,8R]$ have vanishing mass by \eqref{eq:cheap}.
Conditioning on what remains preserves \eqref{eq:cheap},
by positivity of the kernels for $\Gr-1$ and $\EE$.

Write $S=2^t$ for the lower endpoint of the common cell
in the original variable. Given the cell choose $s$
uniformly among primes in $[S,2^{\delta'}S)$, independently
of the pair. This new marginal satisfies
\begin{equation}\label{eq:sprime}
    \Gr(\mathcal L(s))-1=\sum_q(q-1)\Prb(s=q)^2
       \ll_\delta\sum_{S}(1+\log S)\Prb(\text{cell }S)^2=o(1).
\end{equation}
Here the first sum is over primes. The prime count in a
cell is $\asymp_\delta S/\log S$ uniformly since $S\to\infty$.
For the last estimate use \eqref{eq:logcost} on the law
of $r$, noting that the log cells have bounded lengths
and using positivity to sum over their intersections
with unit intervals. Also $s\le e^U$ for large $X$.
We apply Proposition~\ref{prop:chain} with these three
marginal laws. The prime $p$ in \eqref{eq:pband} is
chosen independently of all three divisors given the
cell. For short write $D_d(p)=D_d(p;Q)$.

We will prove
\begin{equation}\label{eq:goalpair}
       \E_{Q,r,r',s}\left|\E_{p\sim\rho_S}
          \big(D_r(p)-D_{r'}(p)\big)\overline{D_s(p)}\right|=o(1).
\end{equation}
Here $\rho_S$ is the law of $p$ in \eqref{eq:pband} given the cell
with lower endpoint $S$, with mass proportional to $1/p$.
By \eqref{eq:common}, replacing each $D_d$ by
$\Phi(dp)c(Q)$ costs $O(\eps)+o(1)$ in this estimate.
The two factors involving $\Phi(p)$ cancel and
$|\Phi(s)|=1$. Since $Q$ is independent and
$\E_Q|c(Q)|^2\ge c_0^2/4$, this gives
$\E|\Phi(r)-\Phi(r')|\ll_{c_0}\eps+o(1)$.
The discarded pairs cost $o(1)$ and $\eps$ is arbitrary.

\subsection{Deleting the last divisibility mark}

Fix $Q$ and take $d=r,r'$ or $s$. The bounds on $i,H,U$
give
\[
      Q,d,S=N^{o(1)},\qquad p=N^{1-o(1)},\qquad
           1\le dp/N<2^{2\delta'},\qquad p\nmid QdM .
\]
We assume $\delta$ small, say below $1/20$.
Let $x$ run through the integers of $[QNX/4,6QNX]$ and
put $y_x=Q\lceil x/Q\rceil$, $z_x=y_x/Q$.
Then
\begin{align}
 D_d(p)&=\frac N{dp}\frac1{QNX}
          \sum_x a\big(x/(QdpX)\big) A_{d,x}(p)+e_d(p),             \label{eq:D}\\
 A_{d,x}(p)&=\frac dN\sum_{\substack{0\le v<N\\ d\mid z_x+v}}
      \psi\left(p^{-1}\frac{z_x+v}{d}\right)
         \prod_j C_j\big(y_x+Q(v+d p h_j)\big),                    \label{eq:Ad}\\
 &\hspace{32mm}\E_{p\sim\rho_S}|e_d(p)|=o(1) .\nonumber
\end{align}
The inverse in the weight is modulo $M$. The last error
bound is uniform in $Q,d$ and in the tests of the prescribed
costs and fixed lists.

To prove these formulas write $Qdp n=x+v_0$ and average
over $v_0\in[QN]$. The marked expression has factor
$1/(QdpX)$ outside the $x$ sum and
$K_{Qd}(x+v_0)K_p(x+v_0)$ inside the $v_0$ mean.
The range of $x$ covers the support. We may freeze the
time weight at $x/(QdpX)$ by uniform continuity, with
error $o(1)$. To delete $K_p$, insert any fixed phases
depending on $p$ before taking the prime average.
Record $x\bmod QdM$, the normalized time $x/(QNX)$
to a fixed precision and all test words on an interval
of length $O(QN)$ around $x$ covering the required
positions. At any fixed accuracy this needs log cardinality
$O((\log(2QN))^2)$. In fact there are boundedly many
blocks since $Q\asymp H$, the offset in a block costs
$O(\log(2QN))$ in log size, and sampling a mixture to
fixed accuracy takes $O(\log(2QN))$ words from a polynomial
net. The residue weight after division by $Qd$ and
multiplication by the inverse of $p$ is determined by
the recorded residue and the index $v_0$.

At fixed record the normalized marked mean in $v_0$
is bounded by a constant, both with and without $K_p$,
since the number of hits is at most $1+N/(dp)$ and
$1+N/d$ respectively. Under independent residues of
$x$ at the primes $p$, the differences are independent
and centered for each prescribed record with the given
residue modulo $QdM$. Apply Hoeffding to their average
with weights comparable to uniform and take the maximum
over records. There are $N^{1-o(1)}$ primes. Thus the
expected maximum is $o(1)$. The product of their moduli
times $QdM$ is $X^{o(1)}$ by \eqref{eq:sizes}, so counting
in $x$ gives the same estimate. The net errors can now
tend to zero. The fixed phases can align the errors
after the sum over $x$, giving the assertion in mean
absolute value. The $N$ positions in the $v_0$ interval
divisible by $Q$ are exactly $y_x+Qv$, $v\in[N]$.
Substituting yields \eqref{eq:D}--\eqref{eq:Ad}.

\subsection{Replacing the prime by a sieve}

For either product in \eqref{eq:goalpair} take two starting
points $x,x'$ in \eqref{eq:D}. In the two inner sums write
\begin{equation}\label{eq:b}
      v=b+d u,\quad 0\le b<d,\qquad
      v'=b'+s u',\quad 0\le b'<s,
\end{equation}
where $b,b'$ are the prescribed solutions modulo $d,s$
and $d=r$ or $r'$. Put $L=N/S$. The three variables
$u,u',p$ are in intervals of lengths comparable to $L$
with constants depending only on $\delta$. For the
product in this calculation we may replace
\begin{equation}\label{eq:sieve2}
  \frac1{\ell}\sum_{\substack{L\le p<2^{\delta'}L\\p\ {\rm prime}}}
              \frac{(\cdots)}p
      \quad\text{by}\quad
  \frac1{\ell\log L}\sum_{L\le p<2^{\delta'}L}
              \frac{\Lambda_w(p)}p(\cdots),
\end{equation}
where $\ell$ is the sum of $1/p$ over the primes in the
left side. The error tends to zero with $w$ after the
limit superior in $X$, uniformly in all these data.
Take $w$ above the prime factors of $M$ and define the
residue factors arbitrarily on nonunits.

Indeed $\ell\log L=\delta'\log 2+o(1)$. The conversion
to $\Lambda$ costs $o(1)$ as in
Section~\ref{sec:observations}. After \eqref{eq:b} the
linear forms involving the step are precisely
\[
                    u+h_j p,\qquad u'+h_j p .
\]
The dilations and initial offsets in the functions of
these forms do not enter the Cauchy--Schwarz estimate.
The periodic factors have period $M$ in the three
variables. The functions of $p/L$ from the time weights,
$1/p$ and $N/(dp),N/(sp)$ after normalization are
uniformly bounded and equicontinuous on the common
compact range. Approximate them by step functions at
arbitrary fixed accuracy. The approximation errors are
uniform in the limit superior since both nonnegative
prime models have bounded means for fixed $w$. Expand
the periodic factors into characters. Apply the
linear forms estimate following \eqref{eq:sieve} and
that formula with order at least $2k+2$, distinguishing
$p$ and using differences of prefix restrictions for the
step functions. This proves \eqref{eq:sieve2}.

At fixed $w$ the remaining problem concerns two bounded
arrays of two variables on $|v|,|n|\ll N$, of the form
\begin{equation}\label{eq:words}
           \prod_j C_j\big(y_x+Q(v+h_j n)\big).
\end{equation}
The two arrays are determined by $Q,x,x'$ and the tests
before drawing any cell. This order is crucial. Expand
each array by convexity in a bounded number of blocks
per factor and use integer affine restriction. It suffices
to handle a single product of words with interval cuts on
$v+h_j n$ in each copy. Indeed the \emph{same} expansion
of the first array is used for $r$ and $r'$, and the
sum of absolute coefficients is bounded. We prove the
required estimate for arbitrary sequences of these choices
in the next section.

\section{Separation using the auxiliary prime}\label{sec:orbits}

The preceding sieve replacement makes the variable $p$
an integer variable on a long interval. The primality of
$s$ will now serve a different purpose. If a common oscillation
persists, a power of $s$ must have a prescribed residue
modulo a growing denominator. Very few primes in the cell
can do this.

\subsection{Qualitative decomposition}

Consider an arbitrary sequence of choices of $Q,x,x'$ and
the two products of words at the end of
Section~\ref{sec:divisors}. The choices are common to
the comparisons with $r$ and $r'$, and independent of
the drawn divisors. By extraction we can use fixed spaces,
and the normalized endpoints of the cuts in the relevant
compact boxes converge. On a product space each uncut
product is one bounded Lipschitz function of a polynomial
map of two variables of bounded degree. We use polynomial
coordinates in a Mal'cev basis, equivalently in exponential
coordinates by the finite group law. A repeated lower
central series gives a rational filtration of bounded
degree for these maps \cite[Lemma 6.7]{GT}.

We use \cite[Lemma 5.1]{P}. On a subsequence and on each
class of $(v,n)$ modulo a fixed $B$ the first such uncut
product equals
\begin{equation}\label{eq:decomp}
                   F^*(v/N,n/N,g_N(v,n)\Gamma)+o(1)
\end{equation}
uniformly on the boxes. Here $F^*$ is continuous, and
the orbit on $G/\Gamma$ is totally equidistributed at
scale $N$. This means Haar distribution on all boxes
with nonempty interior and fixed rational endpoints in
$(v/N,n/N)$, in every fixed residue class of every fixed
modulus. The polynomial $g_N$ has bounded degree and is
defined on the full lattice. The space can be a point.
We have the same description for the other product with
primed data. The spaces and maps can depend on the class.
We take $B$ to be a common multiple including $M$ and the
period of the sieve, with $w$ fixed.

For any fixed positive tolerance we claim that in the
averages of Section~\ref{sec:divisors} the two orbit arguments,
after putting
\begin{equation}\label{eq:suborbit}
        (v,n)=(b+d u,dp),\qquad
        (v',n')=(b'+s u',sp),
\end{equation}
can be integrated against independent Haar measures to
within that tolerance, outside pairs $(d,s)$ of probability
$o(1)$, for $d=r$ or $r'$. The assertion about tolerance
allows constants depending on $w$. We prove first the
equidistribution needed on small boxes.

\subsection{A horizontal obstruction}

Use integer cubes of side comparable to $L=N/S$ in
$u,u',p$, possibly after imposing classes of step $B$
and translating by $O(L)$ in each variable. The comparison
constants here are fixed and may depend on the chosen
subdivision. A failure of equidistribution of the pair on
one such cube at fixed Lipschitz tolerance gives a nonzero
horizontal character on the product with bounded size.
We use Green and Tao \cite[Theorem 8.6]{GT} with the
correction \cite[Section 3]{GTerr}, only on cubes of equal
side lengths. The pullback of the character is a polynomial
whose binomial coefficients of positive total order $j$
are within $O(L^{-j})$ of integers.

There are only finitely many such characters for the
fixed tolerance and data. Write the two real horizontal
polynomials before \eqref{eq:suborbit} as
\[
              \sum_{a,b_1}\alpha_{a b_1}v^a n^{b_1},
                 \qquad
              \sum_{a,b_1}\alpha'_{a b_1}(v')^a(n')^{b_1}.
\]
Their coefficients may depend on $N$. The pullback is
the sum after \eqref{eq:suborbit}. Undoing the fixed step
and the translations of the cube gives, after multiplication
by a fixed integer, distances to integers $O(L^{-j})$ at
each positive order $j$ in \emph{monomials} of $u,u',p$.
Indeed expand the binomial basis and substitute the inverse
affine changes. The integer parts have bounded denominators,
and an error at order $a\ge j$ contributes
$O(L^{-a} L^{a-j})$. The offsets $b,b'$ of
\eqref{eq:suborbit} are still in the expressions at this point.

By further extraction each original coefficient $\alpha$
of order $j>0$ has one of the following properties.
Either it is within $O(N^{-j})$ of a rational of bounded
denominator, or
\begin{equation}\label{eq:escape}
               N^j\|m\alpha\|_{\R/\Z}\to\infty
                               \qquad(m\ge1\text{ fixed}).
\end{equation}
Call the coefficients of the first type regular in this
argument. One can extract successively for the finite
list. Each nonzero component character has a coefficient
satisfying \eqref{eq:escape}. Otherwise some fixed multiple
of the character would vary arbitrarily little modulo one
on a sufficiently small fixed box near zero, contradicting
total equidistribution and its zero Haar mean after
exponentiation.

Take the largest order $j$ with a coefficient satisfying
\eqref{eq:escape} in either polynomial. Higher terms have
regular coefficients. Their contributions at order $j$
after \eqref{eq:suborbit} have bounded denominators up
to errors $O((S/N)^j)$, since $b,b'$ are integers of
size $O(S)$ and $d,s\asymp S$. Indeed the errors at
order $a>j$ are multiplied by at most $O(S^a)$. At order
$j$ a monomial involving the first starting variable can
only contribute its degree $j$ part by retaining that
variable with the original exponent. Hence if such a
coefficient $\alpha$ satisfies \eqref{eq:escape}, we get
\begin{equation}\label{eq:onebad}
                  \|m d^j\alpha\|_{\R/\Z}\ll (S/N)^j ,
\end{equation}
for a fixed positive integer $m$. The second variable
gives the same assertion with $s$. A coefficient involving
only the common step gives instead
\begin{equation}\label{eq:twobad}
           \|m(d^j\alpha+s^j\alpha')\|_{\R/\Z}\ll(S/N)^j .
\end{equation}
It suffices to rule out a probability bounded below
for any of these obstructions, with the chosen nonregular
coefficient. All subsequence choices in this argument
precede the draws of $d,s$.

\subsection{The two estimates on denominators}

In \eqref{eq:onebad} the number $m\alpha$ is within
$O(N^{-j})$ of a rational with denominator dividing
$d^j$. At a given $N$, all these rationals must be the
same modulo one, even across different cells. Indeed
$d\le N^{o(1)}$ uniformly and distinct reduced fractions
are separated by the reciprocal of the product of
their denominators. Denominator one contradicts
\eqref{eq:escape}. A prime $q$ in a larger denominator
must divide every successful $d$, and
\[
                   (q-1)\Prb(q\mid d)^2\le\Gr(\mu)-1=o(1).
\]
This is uniform in $q$. The same proof works for $s$
by \eqref{eq:sprime}. It also treats \eqref{eq:twobad}
if one coefficient is regular, by increasing $m$ by a
fixed factor.

It remains to treat \eqref{eq:twobad} when $\alpha'$
satisfies \eqref{eq:escape}. If it holds with probability
bounded below, for some $d$ a positive proportion of the
primes $s$ in its cell satisfy it. This uses the conditional
independence in the choice of the auxiliary prime.
Two of these primes $s_0,s_1$ differ by $\gg S$, by the
prime number theorem on intervals of fixed relative length.
Subtract \eqref{eq:twobad} at the two primes. The error
$O((S/N)^j)$ is now divided by $|s_1^j-s_0^j|\gg S^j$,
giving
\[
          m\alpha'=a_0/q_0+O(N^{-j}),\qquad
           (a_0,q_0)=1,\qquad q_0\mid s_1^j-s_0^j,\quad q_0\ll S^j.
\]
For any further successful prime $s$ we then have
\begin{equation}\label{eq:power}
                       s^j\equiv s_0^j\bmod q_0
\end{equation}
since $(S/N)^j=o(1/q_0)$. All successful primes are
units modulo $q_0$, as there are at least two distinct
ones. We must have $q_0\to\infty$ by \eqref{eq:escape}.
The number of possible classes in \eqref{eq:power} is
$q_0^{o(1)}$, since the kernel of the $j$-th power map
has size at most $2j$ on units modulo each prime power.
If $q_0\ge S^{1/2}$, counting integers gives at most
$q_0^{o(1)}(1+O(S/q_0))=o(S/\log S)$ choices. Otherwise
Brun--Titchmarsh \cite{MV} gives
\[
                   \ll_\delta \frac{q_0^{o(1)} S}
                                  {\varphi(q_0)\log S}
                              =o(S/\log S).
\]
Both bounds contradict the positive proportion. This
argument used no rate of convergence for the initial
equidistribution.

\subsection{Returning to the weighted sums}

For completeness, subdivide the ranges of the three
variables divided by $L$ into small boxes of fixed mesh,
with the residue conditions imposed separately. Their
ranges are bounded uniformly. Boundary boxes at a cut
$v+h_j n$ or its primed counterpart cost $O(\text{mesh})+o(1)$
in normalized measure since the coefficient of the
starting variable in these coordinates has modulus at
least one. The other interval endpoints have the same
property in their own variables. Within each fixed class
the remaining boxes can use integer cubes of equal sides
after deleting boundary strips of width $O_B(1)$.
Freeze the time variables in the continuous functions
and approximate the resulting observables by Lipschitz
ones at fixed precision. The horizontal argument proves
the required replacement by independent Haar measures.
Indeed any fixed failure along a subsequence would yield
one of the finite list of obstructing characters with
probability bounded below after extraction. The bounds
just proved apply simultaneously to all offsets in
\eqref{eq:suborbit}. The weights are bounded for fixed $w$.

After the replacement use the normalized variables
$v/N,v'/N,p/L$. The sums are Riemann sums with the
factors $d/N,s/N$ in \eqref{eq:Ad} giving the first two
mesh sizes. The residue averages of $v,v'$ modulo $B$
are uniform independently of $p\bmod B$, since $d,s$
are eventually units modulo $B$. The argument of $\psi$
is read by multiplying $z_x+v$ by the inverses of $d,p$
modulo $M$, on sieve classes of positive weight.
When $d$ changes from $r$ to $r'$ the residues coincide
with probability $1-o(1)$ by \eqref{eq:close}. The ratios
$d/S$ differ by $o(1)$ in probability and stay in a fixed
compact interval away from zero. All remaining integrals
therefore differ by $o(1)$ in mean absolute value.
For the cut indicators this follows from the same bound
on the measure near their boundaries. The second copy
and the normalization of the common prime band are unchanged.

These conclusions are uniform in $Q,x,x'$ and the chosen
words, in the following sense. If the mean absolute difference
had a fixed lower bound for some choices, choose such data
before drawing the divisors and perform the preceding
subsequence argument for that sequence of choices.
The contradiction proves the required supremum estimate.
Consequently we can sum over both origins with the
normalizations in \eqref{eq:D}, integrate over $Q$, and
then let $w$ grow in \eqref{eq:sieve2}. This gives
\eqref{eq:goalpair}, proving Proposition~\ref{prop:compare}
and hence the interval part of Theorem~\ref{thm:main}.

\section{Detection of global norms}\label{sec:detection}

We prove Theorem~\ref{thm:detection}. The proof uses only
fixed dilations as $X\to\infty$. We first establish cancellation
against the oscillating part of a nilsequence. We then address
a point about the order of the limits. Once we have chosen a
subsequence and obtained a limiting distribution, a fixed
grid is sufficient for any prescribed precision. The grid
in the theorem may already have been chosen much finer.

\subsection{A totally equidistributed orbit}

Let $g_X$ be a polynomial array of fixed bounded degree on
$G/\Gamma$, totally equidistributed on all fixed progressions
and intervals of positive length in $n/X$, including on
every fixed commensurable lattice cover. For a Lipschitz
$F$ with Haar mean zero we claim that
\begin{equation}\label{eq:irr}
             \frac1X\sum_{n\in J_X} A_X(n)F(g_X(n)\Gamma)=o(1)
\end{equation}
also on every fixed such subinterval and progression.
One may vary $F$ within a bounded Lipschitz ball by
compactness. This is the analogue for integer shifts of
the equidistributed part of \cite[Section 10]{B}.

As in Section~\ref{sec:reduction}, put the local factors at
small primes into a periodic weight with a valuation cap,
then randomize the remaining prime values by independent
unit phases. Here we need only the expectation identity.
The errors from the cap and the large prime squares are
arbitrarily small, without \eqref{eq:modulus}. It suffices
to consider arrays satisfying \eqref{eq:meandilation} at
all sites, since a failure would allow selection of a
sequence of realizations with a lower bound. The randomized
arrays have exact dilations at every fixed integer for
all sufficiently large $X$. Pass to common slope
and rescale to distinct integer shifts as before.
The fixed rational affine reparametrization of the
polynomial in this change preserves total equidistribution.
Indeed failure would give by \cite[Theorem 2.9]{GT} a fixed
nonzero horizontal character after extraction whose
coefficients of order $j\ge1$ were within $O(X^{-j})$
of rationals with bounded denominators. Reversing the
fixed affine change and clearing denominators, also for
a fixed cover, would contradict total equidistribution
of the original orbit.

Use the law and observations of Section~\ref{sec:observations}.
To see that this also works under \eqref{eq:meandilation},
at a fixed rational shift cancel the common factors of its
reduced denominator and the multiplier $d$. This leaves an
integer dilation along a fixed progression of numerators.
The error in mean is still $o(1)$ by bounding the sum of
absolute errors on a full prefix. The same argument applies
when taking a common slope. Thus the dilation identity holds
in the limit law by continuous cylinder approximation,
as in \cite[Section 4.1]{B}. Only such fixed dilations are
used in this section.
In the sum with the nilsequence we may replace $f_j(n+h_j)$
successively by $M_j(n+h_j)$. Indeed a telescoping term
without the nilsequence contains a residual $f_j-M_j$
at one of its positions. Average its $U^s$ norm to the
power $2^s$ on aligned blocks of length $h$, taking $X$
to infinity at fixed $h$ and $s$ greater than the degree.
For a cube in which the sets of positions
$\{n_\epsilon+h_j:1\le j\le k\}$ at all the vertices
are disjoint, the limiting integral is zero. Condition at
one occurrence of the residual, using finite exclusion
for the other exterior means. The alignment and periodic
conditions belong to the base. The fraction of other
cubes is $O_{s,k}(1/h)$ by counting a nontrivial affine
equation on the increments. The direct estimate
\eqref{eq:direct} after scaling by two and then $h\to\infty$
proves the replacement, including interval restrictions
by discarding end blocks. This argument uses the distinctness
of the shifts.

For $P$ along the recovery sequence, use \eqref{eq:recover}
with $P$ in place of $R$ and replace the means by
$O_j(p(n+h_j))$ in the average over primes $P\le p<2P$,
with multiplier $\overline{\Phi(p)}$. The error tends
to zero after the successive limits in $X,P$.
Write $pn=x+v$, $v\in[P]$, averaging over $v$ and summing
over all integer $x$ in a window of length $O(PX)$.
For fixed $p,x$ there is at most one $v=v_p\in[P]$
satisfying $p\mid x+v$. In the normalization $1/(PX)$
for the $x$ sum its contribution is bounded by one, with
the nilsequence read at $(x+v_p)/p$. The coefficients
from the observations use only words in boundedly many
consecutive length $P$ intervals around $x$, since the
positions are $x+v_p+p h_j$. Their possible records in
the limiting law have log cardinality $o(P/\log P)$.
At fixed $P$ the errors from realizing the words on the
integers vanish as before. Time cutoffs can be taken in
$x/(pX)$ with $o(1)$ error, and all periodic factors are
known from $p,v_p$ and the starting residue modulo a
fixed integer $M_1$.

\subsection{Translations of individual copies}

We give the prime translation argument here, since with
only a fixed periodic weight it applies to tori and
higher step groups at once. We use the qualitative
factorization in \cite[Lemma 10.2]{B}, a consequence of
\cite[Theorem 2.9]{GT}. For any bounded-degree polynomial
array $a_X(n)$, along a subsequence one has
\begin{equation}\label{eq:jointfactor}
                     a_X(n)=\epsilon_X(n)h_X(n)\gamma_X(n)
\end{equation}
where $\epsilon_X$ has polynomial logarithmic coordinates
in $n/X$ with convergent coefficients, $h_X$ is totally
equidistributed in a fixed connected rational subgroup
$H$, also on all fixed covers, and $\gamma_X$ is rational
with bounded denominators and periodic modulo the lattice
with a fixed period and finitely many possible values there.
Any integral horizontal form vanishing on the projection
of $H$ therefore has on $a_X$ coefficients of positive
order $j$ within $O(X^{-j})$ of rationals with bounded
denominators. The limiting law jointly with time is
invariant under the elements of $H$ central in the ambient
group. Indeed on a class of the period it is Haar on the
subgroup with the appropriate conjugated lattice, translated
on the right by a fixed rational representative and on
the left by the limiting smooth function of time.

Let the nilpotency class of $G$ be $s\ge1$ and $Z_s$
its last nontrivial lower central subgroup. The case of a
point needs no proof. Approximate $F$ uniformly by finite
Fej\'er sums on $Z_s/(Z_s\cap\Gamma)$. The invariant
component descends to a smaller group and is treated by
induction, since the projected orbit remains totally
equidistributed. This last property also follows by the
horizontal character criterion on any fixed cover.
For a remaining component let
\[
             F(zx)=e(\zeta(\log z))F(x),\qquad
                    e(u)=\exp(2\pi i u),\quad z\in Z_s,
\]
where $\zeta$ is a nonzero linear form integral on the
central lattice. For $s=1$ the invariant component is
the original Haar mean.

Use horizontal coordinates identifying the projected
lattice with $\Z^a$ and write $u_{j,X}$ for the coefficients
of positive orders $1\le j\le d$ of $g_X$ in these
coordinates. Before choosing a prime band, pass to a
subsequence on which all scaled distances in the next
display have limits in $[0,\infty]$ for rational vectors
and fixed denominators. Let
\begin{align*}
 R_l&=\{v\in(\Q^a)^d:
       X^l\operatorname{dist}(\textstyle\sum_j v_j\cdot u_{j,X},
                             m^{-1}\Z)=O(1)
                  \text{ for some fixed }m\ge1\},\\
 E_l&=R_l^\perp\qquad (1\le l\le d).
\end{align*}
These are rational vector spaces, with $E_l$ increasing.
We have
\begin{equation}\label{eq:span}
                     \sum_{l=1}^d\operatorname{pr}_l E_l=\Q^a .
\end{equation}
Otherwise a nonzero rational form annihilating this sum
would, on being placed in position $l$ alone, belong to
$R_l$ for every $l$. A common multiple gives a nonzero
horizontal character with all coefficients within
$O(X^{-l})$ of integers at order $l$. Its phase would
vary arbitrarily little on a sufficiently short fixed
interval near zero in $n/X$, a contradiction.

Fix $P$ and set $W_1=M_1\prod_{P\le p<2P}p$, the product
over primes. On $x=W_1 n+r_0$ retain just the primes with
a contributing $v_p$, and put
\[
                 d_p=W_1/p,\qquad b_p=(r_0+v_p)/p.
\]
Apply \eqref{eq:jointfactor} to the joint orbit of the
$g_X(d_p n+b_p)$ in the product group, at this fixed band
and residue. The variable $n/X$ ranges over a fixed compact
interval here. Let $V$ be the horizontal projection of the
resulting subgroup Lie algebra. For $v\in E_l$ we have
\begin{equation}\label{eq:liftvectors}
              \left(d_p^l\sum_{j\ge l}\binom jl
                              b_p^{j-l} v_j\right)_p\in V .
\end{equation}
Indeed, for any integral form $(k_p)$ annihilating $V$,
the order $l$ coefficient of the joint horizontal
polynomial has the rational approximation from
\eqref{eq:jointfactor}. Thus the vector with entries
$\sum_p k_p d_p^l\binom jl b_p^{j-l}$ for $j\ge l$ and
zero below $l$ belongs to $R_l$. Pair with $v$ and
use rationality of $V$. The initial extraction ensures
that passage to a further subsequence for this orbit
does not enlarge the $R_l$.

Choose integral bases over $\Q$ of the $E_l$. For all
large $p$ the projections in \eqref{eq:span} span modulo
$p$, by a nonzero minor. Fix such a prime in the band.
The integral vectors in \eqref{eq:liftvectors} from these
bases vanish modulo $p$ at every other copy and have $d_p$
a unit at this one. Descending on $l$ we may therefore
realize every projection $\operatorname{pr}_l E_l$ modulo
$p$ at this copy by integral combinations. The higher
terms are already available since $E_l\subseteq E_j$
for $j>l$. Exclude the finitely many primes in the
denominators of these inclusions in the chosen bases,
also before choosing the band. Thus integral vectors in
$V$ can realize any horizontal basis vector at the
chosen copy and zero at the others modulo $p$. This does
not involve a denominator for the joint subgroup.

Brackets of length $s$ span the Lie algebra of $Z_s$ and
depend only on the horizontal inputs. A derived input
would raise the length to at least $s+1$. Here a bracket
of length one means the input itself, in the abelian case.
A fixed integer $C_3$ puts the brackets on integral horizontal
vectors into the logarithmic central lattice after multiplication.
Choose such a bracket on basis vectors with nonzero
integer value $m_0$ under $C_3\zeta$. Use the constructed
integral horizontal vectors for its inputs and lift them
to the joint subgroup Lie algebra. Their bracket times
$C_3$ lies in this algebra, is central in the product
and lies in $p$ times the central lattice at the other
copies. At copy $p$ its value under $\zeta$ is $m_0\bmod p$.
Divide by $p$ and exponentiate. The resulting translation
preserves the limiting law with time, fixes the other copies,
and acts on this one by $e(m_0/p)\ne1$ for all large $p$.

Apply the translations with independent exponents uniform
modulo their respective primes as in \cite[Section 10.5]{B}.
For every prescribed record of observation words the
summands in the prime average are now independent centered
variables of bounded modulus, conditionally on the orbit
points and time before translation. Zero contributions
can be included. With $L_P$ possible records and $m_P$
primes in the band the expected maximum is
$O(\sqrt{\log(2L_P)/m_P})=o(1)$ by Hoeffding.
The maximum depends only on the orbit data, time and
fixed residue. Their marginal law is unchanged by the
translations. No invariance of the arithmetic letters
jointly with the orbit is required. The bound holds on
each residue, uniformly, and the finite approximations
to $F$ may then improve. This proves \eqref{eq:irr}.

\subsection{A fixed grid after extraction}

From any subsequence extract a weak limit
\[
       \frac1X\sum_{n\in J_X} A_X(n)\delta_{(n/X,n)}
                  \longrightarrow b(t,z)\dd t\dd z
                      \quad\text{on }[1,2]\times\bZ .
\]
We have $|b|\le1$ by domination by the unweighted limit.
For clarity use $i$ as the fixed index in the grids of
Theorem~\ref{thm:detection}, and write $b_i$ for the
average of $b$ on the corresponding cells. Then
$\|b-b_i\|_1\to0$ by density of continuous functions and
refinement. For fixed $i$, $T_{i,X}A_X$ equals the
realization $b_i(n/X,n)$ up to $o(1)$ in mean, by the
fixed cell counts and the null boundaries.

On this extracted sequence, for every fixed complexity
bound,
\begin{equation}\label{eq:coarse}
     \limsup_X\sup_V\left|\frac1X\sum_{n\in J_X}
            (A_X-T_{i,X}A_X)(n)V(n)\right|
                             \le\|b-b_i\|_1 ,
\end{equation}
where $V$ ranges over waves with that bound.
Choose nearly maximizing waves. Extract limits of the cut
endpoints and observables, and apply \eqref{eq:jointfactor}
to the orbit. On each class of the rational period take
the fixed right representative $\gamma$ and use the
totally equidistributed part on
$H/(H\cap\gamma\Gamma\gamma^{-1})$. Freeze the left
translation on short intervals of normalized time.
Subtract the Haar mean of the resulting observable.
The centered part contributes zero in the limit by
\eqref{eq:irr}, and also against $b_i$ by equidistribution.
This leaves a test of time and residues bounded by one,
up to an arbitrarily small error from freezing time.
Its integral against $b-b_i$ is bounded by the right
side of \eqref{eq:coarse}, regardless of the number of
classes. The same bound results for a trivial subgroup.

\subsection{A grid chosen before extraction}

Write $T_{q,m}$ for the projection specified by $n\bmod q$
and $\lfloor mn/X\rfloor$ with the two parameters of
Theorem~\ref{thm:detection}. We need a bound uniform in
the number of points in a cell. Put $D=X/m$. If $D\le q$
all nonempty cells are singletons. Otherwise $D>q\to\infty$.
Put $L=\lfloor D/q\rfloor$ and define, for $u\in[0,1)$,
\[
       d(u)=\#\{j\in\Z:0\le u+jq/D<1\},\qquad
       k_j(u)=\frac{2L+1}{d(u)}\,\ind_{[0,1)}(u+jq/D).
\]
Then, except possibly at the isolated point $2X$,
\begin{equation}\label{eq:gridkernel}
       T_{q,m}V(n)=\frac1{2L+1}\sum_{|j|\le L}
                         k_j(\{n/D\})V(n+jq)
                          \qquad(n\in J_X).
\end{equation}
The fractional part is denoted by braces. The cell
condition automatically keeps the translated argument
in the interval. We have $d(u)=L$ or $L+1$. The functions
$k_j$ are bounded by three and have uniformly bounded
variation on the circle. Indeed
$d(u)=\lceil(1-u)D/q\rceil+\lfloor uD/q\rfloor$ has
$O(L)$ jumps, each causing a change of $O(1/L)$ in the
prefactor. The cut adds bounded variation.

Convolve on the circle with a Fej\'er kernel of sufficiently
large fixed degree for a prescribed $L^1$ accuracy.
The approximation is uniform in $j,q,m$ by bounded variation.
The mean error at the sampled points $\{n/D\}$ satisfies
the same bound up to $O(1/D)+O(1/X)$ since each of the $m$
time cells samples $[0,1)$ at mesh $1/D$ and the absolute
errors still have bounded variation. Thus for a wave $V$,
\eqref{eq:gridkernel} is approximable in mean by a linear
combination with bounded sum of absolute coefficients of
\[
                          e(a n/D)V(n+jq)
\]
for bounded integers $a$. These are waves of fixed enlarged
complexity, by translation of the polynomial and adjoining
a circle. Their interval cuts are allowed to move.

For fixed $i$ the projection $T_{q,m}$ fixes $T_{i,X}A_X$
up to $O(Q_i/m+Q_i/X)$ in mean for large $X$. Indeed
$Q_i\mid q$ eventually and only fine intervals meeting
a coarse endpoint matter. Put $B_X'=A_X-T_{i,X}A_X$.
In pairing the residual $A_X-T_{q,m}A_X$ with a wave
we can therefore use $B_X'-T_{q,m}B_X'$ up to $o(1)$,
then transfer $T_{q,m}$ to the wave by self-adjointness.
Apply the preceding approximation, then \eqref{eq:coarse}.
Choose its accuracy first and $i$ large afterwards for
the enlarged lists and coefficient bound. This proves
the asserted convergence against waves on a further
subsequence of every subsequence, hence on the full
sequence. A failure in the iterated limit \eqref{eq:grid}
for waves would give a diagonal failure of this assertion
with $q=m=Q_{i(X)}$, $i(X)\to\infty$.

Finally the order one residual has mean zero. At each
higher fixed order, a lower bound for the norm would
give a wave correlation bounded away from zero by the
inverse theorem recalled in Section~\ref{sec:observations},
after dividing the residual by two. The complexity depends
only on the order and the lower bound. This proves
Theorem~\ref{thm:detection} and completes
Theorem~\ref{thm:main}.

\section{Constructing the weights}\label{sec:converse}

We prove Theorem~\ref{thm:choice} and return to the sign
example. The construction in \cite[Section 7]{P} can be
made with varying functions. There are two points to
check. Only the site with \emph{smallest} threshold can
be left to the end of the frequency selection, and the
losses in absolute value between thresholds must be
controlled separately. For the separation of local and
archimedean factors for pretentious pairs compare Klurman
\cite[Theorem 1.3 and Corollary 1.4]{Klu}.

\subsection{Necessity}

A large $U^s$ norm gives a large sum on a progression
of bounded step by Theorem~\ref{thm:detection}. From
such a sum, \eqref{eq:pret} with the given $C$ and
\eqref{eq:modulus} give \eqref{eq:criterion}.
Take a further subsequence on which all values on fixed
prime powers converge. At any fixed prime $p$, exclude
the $n$ with some $v_p(L_j(n))$ above a large fixed
bound. Their density is arbitrarily small by counting
in fixed classes. Among the remaining finitely many
valuation patterns at least one attained pattern must
have a nonzero limiting product, since all the other
factors in the summand have modulus at most one.
Choose $n_p$ attaining it. These choices are possible
for all primes on the same subsequence. This proves
necessity of \eqref{eq:local}.

\subsection{Local adjustment}

Conversely suppose the third condition of
Theorem~\ref{thm:choice}. Arrange $y_k=y_*$ on a subsequence.
Take limits of the prime-power values, denoting them by
$f_{j,\infty}(p^e)$, and take $\chi$ fixed and $t\to t_0$.
The losses in modulus satisfy \eqref{eq:modulus} through
each site's own threshold, since $1-|f_j(p)|$ is bounded
by the defect of the product at $p\le y_*$. Fix a finite
set $S$ of primes including the divisors of the conductor,
the primes up to $10k$, those dividing a slope and those
dividing any nonzero determinant $a_i b_j-a_j b_i$.
Write $\chi$ on units as a product of local characters
$\chi_p$ on $\Z_p^\times$, $p\in S$, allowing trivial ones.

At $p\in S$ put $v_j=v_p(L_j(u))$, $u_j=p^{-v_j}L_j(u)$
for $u\in\Z_p$ off the null set of roots. Choose unit
characters $\chi_{j,p}$ of finite conductor and phases
$\lambda_{j,p}$ with
\begin{equation}\label{eq:prescribed}
       \prod_j\chi_{j,p}=\chi_p,\qquad
       \prod_j\lambda_{j,p}=
            p^{-it_0}\prod_{\ell\in S,\ \ell\ne p}
                                  \overline{\chi_\ell(p)}
\end{equation}
so that
\begin{equation}\label{eq:localint}
    \int_{\Z_p} w_p(u)\prod_j f_{j,\infty}(p^{v_j})
                  \lambda_{j,p}^{v_j}\chi_{j,p}(u_j)\,\dd u\ne0 .
\end{equation}
We use Haar probability and $w_p=1$ if $k\ge2$, a residue
class indicator if $k=1$.

For clarity, take any initial choices in \eqref{eq:prescribed}.
The integrand before $w_p$ is constant and nonzero near
$n_p$ by \eqref{eq:local}. For $k=1$ take a class there.
For $k\ge2$ use the argument of \cite[Lemma 7.3]{P}.
The ratio $r=L_1(u)/L_k(u)$ has continuous inverse near
the indicated value, given by
$u=(b_1-rb_k)/(ra_k-a_1)$. Prescribe its valuation and
a sufficiently precise class of its unit part. The preimage
lies in that neighborhood and has positive measure.
The integral with this restriction is nonzero.
By Fourier inversion on $\Z$ and a finite unit group,
some multiplier $\lambda^{v_1-v_k}\xi(u_1/u_k)$ gives
a nonzero integral without the restriction. Absorb its
two factors into the choices at sites $1,k$ with opposite
exponents, preserving \eqref{eq:prescribed}.

\subsection{Fitting all but the last site}

Define completely multiplicative phases on the positive
integers by
\[
        \Theta_j(u)=\prod_{p\in S}
                \chi_{j,p}\big(u/p^{v_p(u)}\big).
\]
On integers prime to $S$ these agree with Dirichlet
characters of bounded conductor. With $\ph(z)=z/|z|$
for $z\ne0$, $\ph(0)=1$, put
\[
         \phi_j(p)=
          \begin{cases}
           \ph(f_j(p))\overline{\Theta_j(p)},&p\notin S,\\
           \overline{\Theta_j(p)\lambda_{j,p}},&p\in S .
          \end{cases}
\]
For $p\in S$ we have $\prod_j\phi_j(p)=p^{it_0}$.
Outside $S$ the product is $\ph(g_X(p))\overline{\chi(p)}$
when all factors are nonzero. The distance of $\prod_j\phi_j$
from $n^{it}$ up to $y_*$ is bounded, also accounting for
zeros. Indeed replacing the disk values by their phases
costs at most $\sum_{j,p\le y_*}(1-|f_j(p)|)/p$ in the
sum of real defects by telescoping.

We recall the uniform resonance calculation from
\cite[(7.2)]{P}, using the method of \cite{Sound}.
Put $L=\log X$, $H_1=\lceil(\log L)^2\rceil$ and
$z=L/H_1^2$. For arbitrary phases $\phi(p)$ choose $u$
on $[X^{1/4},X^{1/2}]$ with density proportional to
\[
               \left|\prod_{p\le z}\sum_{a=0}^{H_1-1}
                          \overline{\phi(p)}^a p^{iau}\right|^2 .
\]
The number of terms before squaring and the largest
integer index are both $X^{o(1)}$, by $H_1 z=o(L)$.
Integration of a nonconstant ratio of these integers,
including an extra prime $\le z$, gives normalized mean
$O(X^{-1/2+o(1)})$. The diagonal pairs in the numerator
of $\E p^{iu}$ have indices $a',p a'$, a fraction
$1-1/H_1$ of the possible $a'$. Thus for $p\le z$,
\[
                   \E p^{iu}=(1-1/H_1)\phi(p)
                                      +O(X^{-1/2+o(1)}).
\]
In particular we may achieve
\begin{equation}\label{eq:resonator}
                  \sum_{p\le z}|p^{iu}-\phi(p)|^2/p=o(1)
\end{equation}
uniformly in the phases, since $\log\log z=o(H_1)$.

For $j<k$ use this choice $t_j=u$ with $\phi_j$.
Put $t_k=t-\sum_{j<k}t_j$, also for $k=1$.
The distance of $\phi_k$ from $n^{it_k}$ up to
$\min(z,y_k)$ is bounded by the product distance just
proved and \eqref{eq:resonator} at the other sites.
This is where $y_k=y_*$ is used. The reciprocal mass
from $z$ to $(\log X)^C$ if nonempty is $O_C(1)$.
By \eqref{eq:modulus} it follows that
\begin{align}
      \sum_j\sum_{p\le y_j}
         \frac{1-\Re(f_j(p)\overline{\Theta_j(p)}p^{-it_j})}p
                     &=O(1),                                      \label{eq:fit}\\
      \overline{\Theta_j(p)}p^{-it_j}&\longrightarrow\lambda_{j,p}
                          \qquad(p\in S).                         \label{eq:fixedfit}
\end{align}
For the last site in \eqref{eq:fixedfit} use
\eqref{eq:prescribed} and $t\to t_0$.

\subsection{Taking the average}

Use the weights $B_j(d)=\Theta_j(d)d^{it_j}$ on cofactor
arguments. For large $X$ these are the indicated character
twists, since $y_*\to\infty$. Put
\[
          H_j(u)=f_j(S_{y_j}(u))\,
                  \overline{\Theta_j(S_{y_j}(u))} S_{y_j}(u)^{-it_j}.
\]
Then $F_j(u)=u^{it_j}\Theta_j(u)H_j(u)$ exactly.
Since $|t_j|\ll_k\sqrt X+O(1)$ and $\sum_jt_j=t$,
\[
        \prod_j L_j(n)^{it_j}=
           \left(\prod_j a_j^{it_j}\right)n^{it}
                           +O_{\mathbf L,k}(X^{-1/2})
\]
uniformly on $J_X$. The bounded additive constant in the
height bound is harmless for sufficiently large $X$.

We use the local integration formula of \cite[Lemma 7.2]{P}.
For multiplicative $H_j$ bounded by one, equal to one on
powers of primes above $y_j\le(\log X)^C$, it replaces
the mean of $w(n)F(n/X)\prod_j H_j(L_j(n))$ by
\[
               \int_1^2 F(x)\,\dd x
                 \int_{\bZ}w(u)\prod_j H_j(L_j(u))\,\dd u+o(1)
\]
uniformly for fixed period, bounded $w$ and uniformly
bounded $F$ of bounded variation with a common bound.
The formula interprets the factors on $\bZ$ by their
local products. Its uniformity follows by truncating
the divisor convolution of each $H_j$ at $X^{1/(100k)}$.
The coefficients are bounded by the divisor function
and supported on integers with prime factors at most
$Y=\max_j y_j$. The tail on each side is bounded by
$O(X^{-1/(100k\log Y)}(\log Y)^{O_k(1)})$ for large $Y$,
by inserting the power $d^{1/\log Y}$ on divisors in
the absolute moment estimate there. The truncated
divisibility constraints can be counted in one residue
class or are inconsistent.

Take $F(x)=x^{it}$, and use
$w(u)=\prod_{p\in S} w_p(u)\prod_j\Theta_j(L_j(u))$.
This last weight admits periodic approximations to any
fixed mean accuracy on both sides. Cap the valuations at
the finitely many primes in $S$, using zero beyond the
cap. The required unit residues are then fixed finite
data. We can let the cap grow after the limit superior
in $X$.

The local integral at each $p\in S$ tends to
\eqref{eq:localint} by \eqref{eq:fixedfit} and dominated
convergence, using the extracted limits at every fixed
power. At $p\notin S$ the roots are distinct and simple
modulo $p$. Hence the local integral $C_p$ satisfies
\[
     \log|C_p|=
         -\frac1p\sum_{j:p\le y_j}(1-\Re H_j(p))+O_k(p^{-2}).
\]
Indeed the probability of exact valuation one at a given
site is $1/p-1/p^2$, and $|C_p-1|\le2k/p$.
The product of the moduli is bounded below by \eqref{eq:fit}.
The real-variable integral has modulus
\[
                \left|\frac{2^{1+it}-1}{1+it}\right|
                                  \ge (1+t^2)^{-1/2}.
\]
Thus we obtain a sum of modulus $\gg X$ on the entire
dyadic interval for $k\ge2$, and in a fixed class there
for $k=1$ by the Chinese remainder theorem. A sum on
such a class implies a positive lower bound for $U^2$
by expansion in characters and the direct estimate
\eqref{eq:direct} for linear phases. This gives both
existence statements in Theorem~\ref{thm:choice}.

\section{What separate finite messages reveal}\label{sec:labels}

The sign in the opening example assigns the same element
of $\Z/2\Z$ to a moving interval of primes at both sites.
What if we assign a different vector to each prime? Two
features will matter. A type of prime which occurs very
often creates a symmetry of the joint observations. A type
whose expected number of occurrences stays bounded may
still affect the answer, and we will use a separate code
for these primes.

For comparison, \cite[Theorems 1.1, 1.2 and Section 6]{Erase}
studies finite messages about Liouville signs of the full
integers after erasing two ranges of prime factors, using
Dirichlet GRH for upper bounds. Here the labels themselves
are supported on a moving range. The upper bound will
follow from Theorem~\ref{thm:main}.

\subsection{The information in a quotient}

Let $k\ge2$ and $G=\prod_{j=1}^k G_j$ with the $G_j$ finite
abelian groups, written additively. Let $w=w_X\to\infty$,
$w<y=y_X$, and assign to each prime $w<p\le y$ a vector
$a(p)=(a_1(p),\ldots,a_k(p))\in G$ which may vary arbitrarily
with $X$. For uniform $n\in J_X$ the labels to be predicted
are $Z=(Z_j)_j$, where
\[
           Z_j=\sum_{w<p\le y}v_p(L_j(n))\,a_j(p).
\]
Write $D$ for the tuple of messages, one at each site,
the $j$-th message an arbitrary function of
$R_y(L_j(n))$ with at most $b$ possible values. The decoder
may also receive the residue of $n$ modulo a fixed integer
as part of $D$. All the rules may depend on $X$.

Pass to any sequence on which the following limits exist
in $[0,\infty]$ for all types $a\in G$. Define
\begin{equation}\label{eq:types}
      \lambda_a=\lim_X\sum_{\substack{w<p\le y\\a(p)=a}}\frac1p,
              \qquad H=\langle a:\lambda_a=\infty\rangle\le G.
\end{equation}
In the definition of $H$ use the whole vector at a prime.
For example the vector $(1,1)$ in $(\Z/2\Z)^2$ generates
just the diagonal.

\begin{thm}\label{thm:messages}
Suppose $y\le(\log X)^{1+o(1)}$.
\begin{enumerate}
\item For each fixed $b$ the total variation distance of
$(Z,D)$ from $(Z+U_H,D)$ tends to zero uniformly over the
messaging rules. Here $U_H$ is independent and uniform on
$H$. This assertion holds also for $y\le(\log X)^C$ with
any fixed $C$.
\item For any $\epsilon>0$ one can choose $b$ fixed and
messages for which the coset $Z+H$ can be recovered with
probability at least $1-\epsilon-o(1)$. If $\lambda_a=0$
for every $a\notin H$, one symbol in $G/H$ at each site
gives probability $1-o(1)$.
\item For a bounded real payoff $g(z,c)$ with actions
$c$ in a finite set, let $V_b(X)$ be the largest expected
payoff with these message sizes. Then
\begin{align}
   \lim_{b\to\infty}\liminf_X V_b(X)
    &=\lim_{b\to\infty}\limsup_X V_b(X)\nonumber\\
    &=\lim_X\E\max_c\frac1{|H|}\sum_{h\in H}g(Z+h,c).
                                                         \label{eq:opt}
\end{align}
In particular for exact recovery of $Z$ the value is
$1/|H|$.
\end{enumerate}
\end{thm}

The sizes in the second assertion can depend on the
limiting masses. In the presence of finite positive masses
the theorem leaves open the optimum at a prescribed small
alphabet.

\subsection{The symmetry forced by the prime test}

For a character $\xi=(\xi_j)_j$ of $G$ nontrivial on $H$,
fix any tuple of messages and residue. Its indicator times
$\xi(Z)$ is a product of the form \eqref{eq:product} with
completely multiplicative phases. The product of the prime
values is $\xi(a(p))$ on the specified range and one elsewhere.
If this expectation stays away from zero, the product
condition gives bounded distance to $\chi n^{it}$ up to $y$
with both parameters bounded. Extract a fixed $\chi$ and
a limit $t_0$ of $t$. At every fixed prime the product is
eventually one. Fatou's lemma gives
$\cD(1,\chi n^{it_0};\infty)<\infty$. The prime number
theorem in fixed progressions with partial summation
forces $\chi$ principal and $t_0=0$.

If $l$ is the exponent of $G$, taking $l$-th powers
now gives bounded distance of one from $n^{ilt}$ up to
$y$. Hence $|t|\log y=O(1)$. Indeed by the classical
remainder in the prime number theorem the squared distance
is
\[
          \int_{\log 2}^{\log y}(1-\cos(ltv))\,\frac{\dd v}v+O_l(1)
\]
for bounded $t$, and the integral diverges if
$|t|\log y\to\infty$. Thus $n^{it}$ is itself at bounded
distance from one up to $y$. This contradicts
\[
            \sum_{w<p\le y}\frac{1-\Re\xi(a(p))}p\to\infty ,
\]
which follows from \eqref{eq:types}. Fourier inversion and
summation over the bounded number of outcomes give the
first assertion. There is no division by the mass of a
particular tuple of messages.

\subsection{A way to transmit differences}

For any fixed finite abelian group $A$ and any assignment
$c(p)\in A$ in our range, let $Z^c_j=\sum_p v_p(L_j(n))c(p)$
using this \emph{same} assignment at every site. We can
send symbols $D_j^c\in A$ so that
\begin{equation}\label{eq:diffcode}
         Z^c_1+D^c_1=\cdots=Z^c_k+D^c_k
                         \quad\text{with probability }1-o(1).
\end{equation}
This adapts the construction of \cite[Section 10]{P}.
We give the details for moving prime values.

Use the cyclic decomposition and take $A=\Z/l\Z$.
Define a completely multiplicative phase $\xi$ by
$\xi(p)=e(c(p)/l)$ on the range and one elsewhere.
Use \eqref{eq:resonator} with $\phi(p)=\xi(p)$. Since
$\sum_{z<p\le y}1/p=o(1)$ when $y>z$ in this range of
thresholds, there is $u\in[X^{1/4},X^{1/2}]$ with
\[
                    \sum_{p\le y}|\xi(p)-p^{iu}|^2/p=o(1).
\]
For $H_0(m)=\xi(m) S_y(m)^{-iu}$, the single-site local
formula in Section~\ref{sec:converse} gives
$|\E H_0(L_j(n))|=1-o(1)$. Indeed each fixed prime power
has value tending to one by complete multiplicativity.
The remainders $O(p^{-2})$ in the logarithms of the local
moduli therefore tend to zero at each fixed prime and
are summable. It follows that for suitable deterministic
phases $\alpha_j$,
\begin{equation}\label{eq:spin}
          \E\left|\alpha_j\,e(Z^c_j/l) R_y(L_j(n))^{iu}
                                   -n^{iu}\right|^2=o(1).
\end{equation}
Here we absorb $a_j^{iu}$ from the slope into the rotation,
using $L_j(n)^{iu}=(a_j n)^{iu}+o(1)$ uniformly.

Label the $l$ equal consecutive half-open arcs of the
circle in positive order by $\Z/l\Z$. Observer $j$ sends
the label of $\alpha_j R_y(L_j(n))^{iu}$. Multiplication
by $e(Z^c_j/l)$ adds $Z^c_j$ to that label. The common
point $n^{iu}$ becomes uniform on the circle since for
every fixed nonzero integer $b'$ its $b'$-th moment is
$O_{b'}(1/u+(1+u)/X)$ by integration and variation.
Outside fixed small neighborhoods of the arc boundaries,
\eqref{eq:spin} gives agreement with the label of the
common point except with probability $o(1)$. Let the
neighborhoods shrink after the limit. This proves
\eqref{eq:diffcode}, also simultaneously for any fixed
number of assignments.

\subsection{Recovering the coset}

Write $\iota_j:G_j\to G$ for the coordinate injection and
$\pi:G\to G/H$ for the quotient. First use only the
primes with $a(p)\in H$. On these primes define
$c_j(p)=\pi(\iota_j(a_j(p)))$, and put $c_j(p)=0$ on
the others. Then $\sum_j c_j(p)=0$, and the contribution
of these primes to $\pi(Z)$ is
\[
       \sum_{j<k}\sum_p
            (v_p(L_j(n))-v_p(L_k(n)))c_j(p).
\]
Use \eqref{eq:diffcode} with the assignment $c_j$
for the pair $j,k$. Site $j$ sends $-D^{c_j}_j$ and
site $k$ sends the sum of its $D^{c_j}_k$ over $j<k$.
The sum of all the transmitted elements is the required
contribution with probability $1-o(1)$. If the other
primes have total reciprocal mass $o(1)$, they affect
no site except with probability $o(1)$ by counting
multiples, proving the one-symbol assertion.

For each type outside $H$ distribute its primes among
$K$ boxes with reciprocal mass per box at most the
total for that type divided by $K$, plus $1/w$. Assigning
each prime to a currently lightest box suffices. With
probability $1-O(1/K)-o(1)$ every box has at most one
occurrence across all forms, counting multiplicity. In
fact prime squares cost $O_k(\sum_{p>w}p^{-2}+y/X)$,
and a sufficiently large prime cannot divide two forms.
For distinct primes $p,q$ and prescribed sites the
probability of both occurrences is at most
$1/(pq)+O(1/X)$ by the Chinese remainder theorem.
Sum the squared masses of the boxes, with total counting
error $O_k(y^2/X)$. The constants may depend on the
finite limiting masses.

Apply \eqref{eq:diffcode} to the indicator of each box
modulo three. Subtracting the last count from the first
$k-1$ gives the zero vector for no hit, a coordinate
vector for a hit among the first $k-1$ sites, and the
vector of all $-1$ for a hit at the last site. These
possibilities are distinct even for $k=2$. We therefore
recover the contribution of all the remaining primes with
error probability $O(1/K)+o(1)$. Taking $K$ large and
fixed proves the second assertion of Theorem~\ref{thm:messages}.

\subsection{The value of the information}

The law of $Z$ has a limit. Indeed the local formula
in Section~\ref{sec:converse} gives $\E\xi(Z)$ up to
$o(1)$ by multiplying the factors
\[
                1+\frac1p\sum_j(\xi_j(a_j(p))-1)+O_k(p^{-2})
\]
over the assigned primes, for each character $\xi$.
Since $w\to\infty$, the squared errors in taking the
logarithms sum to $o(1)$. Equivalently, the limiting law
is that of
\[
            U_{H'}+\sum_{a:\lambda_a<\infty}\sum_j
                                 N_{a,j}\,\iota_j(a_j),
    \qquad H'=\langle \iota_j(a_j):\lambda_a=\infty,\
                                     1\le j\le k\rangle ,
\]
where the Poisson variables $N_{a,j}$ of means $\lambda_a$
and the uniform element $U_{H'}$ are all independent.
Indeed a character nontrivial on $H'$ gives a vanishing
coefficient, and the others give exactly the exponential
formula for these Poisson laws. The subgroup $H'$ may
be larger than $H$.

For a decoder acting on $D$, the first assertion allows
us to average the payoff over translations by $H$ at
cost $o(1)$ for each fixed alphabet. This gives the upper
bound in \eqref{eq:opt}. The maximum of the averaged
payoff depends only on the coset, so the second assertion
allows an action attaining it except on a set of arbitrarily
small probability. Boundedness gives the reverse bound.
For exact recovery the largest averaged payoff on each
coset is $1/|H|$. This proves the theorem.

In the opening example there is just one assigned type
$(1,1)$ with divergent mass. Here $H'=(\Z/2\Z)^2$ and
$H$ is the diagonal of order two. The coset is specified
by the product of the two signs, and one bit at each
site recovers it with probability $1-o(1)$. Translation
by the diagonal flips either individual sign. This
explains why the same observations leave the first
sign unpredictable.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in
formulating the questions, developing the arguments,
finding a counterexample to a preliminary converse,
writing the manuscript, checking sources and conducting
the internal reviews. The proofs are proposed arguments.
No part is claimed to have been verified and understood
by a human. The formal checks of ordinary Chowla correlations
do not verify the results of this article.


\clearpage
\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{5pt}

\bibitem{Anon}
Anon.,
\emph{Uniform quantitative binary Elliott correlations and
unconditional all-scales Erd\H os--Pomerance--S\'ark\"ozy asymptotics},
preprint (2026).
\href{https://github.com/Visio-Vanitas/all-scales-eps-elliott/blob/9c96d9e6c965f45ed619282d6a56b16301c3eaa8/paper/main.tex}{Revision \texttt{9c96d9e6c965}}.

\bibitem{FH}
N.~Frantzikinakis and B.~Host,
\emph{Higher order Fourier analysis of multiplicative functions and
applications}, J. Amer. Math. Soc. \textbf{30} (2017), 67--157.
Cited version \arp{1403.0945v2}.

\bibitem{GT}
B.~Green and T.~Tao, The quantitative behaviour of polynomial
orbits on nilmanifolds, \emph{Ann. of Math.} (2) \textbf{175}
(2012), 465--540. \doi{10.4007/annals.2012.175.2.2}.
Cited version \arp{0709.3562v6}.

\bibitem{GTerr}
B.~Green and T.~Tao, On the quantitative distribution of
polynomial nilsequences---erratum, \emph{Ann. of Math.} (2)
\textbf{179} (2014), 1175--1183.
\doi{10.4007/annals.2014.179.3.8}. See \arp{1311.6170v3}.

\bibitem{GTZ}
B.~Green, T.~Tao and T.~Ziegler, An inverse theorem for the
Gowers $U^{s+1}[N]$-norm, \emph{Ann. of Math.} (2)
\textbf{176} (2012), 1231--1372.
\doi{10.4007/annals.2012.176.2.11}. Cited version \arp{1009.3998v5}.

\bibitem{Kel}
Kel5-pixel, \emph{Ordinary three-point Chowla correlations},
Lean repository (2026).
\href{https://github.com/Kel5-pixel/ordinary-three-point-chowla/blob/4af3a8d1f9c857756e884b36cd65119ed6385940/ThreeSite.lean\#L422-L435}{\texttt{ThreeSite.lean}, lines 422--435, revision \texttt{4af3a8d1f9c8}}.

\bibitem{Klu}
O.~Klurman,
\emph{Correlations of multiplicative functions and applications},
Compos. Math. \textbf{153} (2017), 1622--1657.
Cited version \arp{1603.08453v1}.

\bibitem{KMT}
O.~Klurman, A.~P.~Mangerel and J.~Ter\"av\"ainen,
\emph{On Elliott's conjecture and applications},
Proc. Lond. Math. Soc. (3) \textbf{133} (2026), e70205.
Cited version \arp{2304.05344v2}.

\bibitem{LSS}
J.~Leng, A.~Sah and M.~Sawhney,
\emph{Quasipolynomial bounds on the inverse theorem
for the Gowers $U^{s+1}[N]$-norm}, \arp{2402.17994v3} (2024).

\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan, The large sieve,
\emph{Mathematika} \textbf{20} (1973), 119--134.
\doi{10.1112/S0025579300004708}.

\bibitem{OAI7}
OpenAI, \emph{Ordinary two-point correlations of multiplicative functions},
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Ordinary-two-point-correlations-of-multiplicative-functions-September-24-2026/final.pdf}{preprint of 24 September 2026},
OpenAI Math, revision \texttt{0a7d702ba75d}.

\bibitem{E}
B.~Pouly, \emph{An inverse theorem for affine correlations of
multiplicative functions}, Zenodo (2026).
\doi{10.5281/zenodo.25210647}. See also
\href{https://hexagonmath.org/2612.02133v1}{Hexagon 2612.02133v1}.

\bibitem{P}
B.~Pouly, \emph{A product criterion for ordinary correlations of
multiplicative functions}, Zenodo (2026).
\doi{10.5281/zenodo.25212956}. See also
\href{https://hexagonmath.org/2612.02154v1}{Hexagon 2612.02154v1}.

\bibitem{Erase}
B.~Pouly, \emph{Predicting Liouville signs after erasing prime
factors}, Zenodo (2026). \doi{10.5281/zenodo.25219067}. See also
\href{https://hexagonmath.org/2612.02214v1}{Hexagon 2612.02214v1}.

\bibitem{B}
B.~Pouly, \emph{Ordinary correlations of multiplicative functions
on Beatty sequences}, Zenodo (2026).
\doi{10.5281/zenodo.25257985}. See also
\href{https://hexagonmath.org/2612.02548v1}{Hexagon 2612.02548v1}.

\bibitem{Renard}
T.~Renard, \emph{Truncated pretentious distances of multiplicative
arithmetic functions}, \arp{2609.37332v1} (2026).

\bibitem{Sound}
K.~Soundararajan,
\emph{Extreme values of zeta and $L$-functions},
Math. Ann. \textbf{342} (2008), 467--486.
Cited version \arp{0708.3990v2}.

\bibitem{TTlog}
T.~Tao and J.~Ter\"av\"ainen,
\emph{The structure of logarithmically averaged correlations
of multiplicative functions, with applications to the Chowla
and Elliott conjectures}, Duke Math. J. \textbf{168} (2019),
1977--2027. Cited version \arp{1708.02610v2}.

\bibitem{TT}
T.~Tao and J.~Ter\"av\"ainen,
\emph{The structure of correlations of multiplicative functions at almost
all scales, with applications to the Chowla and Elliott conjectures},
Algebra Number Theory \textbf{13} (2019), 2103--2150.
Cited version \arp{1809.02518v2}.

\bibitem{TTprime}
T.~Tao and J.~Ter\"av\"ainen,
\emph{Quantitative bounds for Gowers uniformity of the M\"obius and von
Mangoldt functions},
J. Eur. Math. Soc. \textbf{27} (2025), 1321--1384.
Cited version \arp{2107.02158v4}.

\bibitem{V}
V.~Vojdanovski, \emph{Ordinary Chowla correlations of all orders},
\href{https://hexagonmath.org/2612.02033v2}{Hexagon 2612.02033v2}
(2026). All locators in this article refer to that version.
See also the
\href{https://github.com/Vlado-V/ordinary-chowla/tree/eb022d3b81880c295389e55757edebb56e03eb8d}{repository at revision \texttt{eb022d3b8188}}.

\bibitem{WPPoly}
P.~Wu and Q.~Peng, \emph{Uniform polynomial twists of two-point
multiplicative correlations, quantitative affine-form decay,
and disjointness for continuous skew products}, Zenodo (2026).
\doi{10.5281/zenodo.25115898}.

\bibitem{WPNil}
P.~Wu and Q.~Peng, \emph{Uniform nilsequence twists of two-point
Chowla correlations, higher-order Gowers uniformity, and
zero-smoothness M\"obius disjointness over nilrotations},
Zenodo (2026). \doi{10.5281/zenodo.25116286}.

\bibitem{WPMove}
P.~Wu and Q.~Peng, \emph{Moving nilsequences in multiplicative
correlations and M\"obius disjointness on nilmanifold extensions
and infinite tori}, Zenodo (2026).
\doi{10.5281/zenodo.25122325}.

\bibitem{ZL}
T.~Zhu and Z.~Luo, \emph{The uniform quantitative binary Elliott theorem},
Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25153564}{DOI 10.5281/zenodo.25153564}.

\end{thebibliography}
\end{document}